\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array,xcolor,fancyhdr,enumitem}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds}
\usepackage[font=small,labelfont=bf]{caption}
\tikzset{flowbox/.style={draw=ink!65,rounded corners=2pt,fill=ink!3,align=center,inner sep=6pt,font=\small},
 important/.style={flowbox,draw=teal!85,fill=teal!7},
 flowarrow/.style={-{Stealth[length=2.2mm]},thick,draw=ink!75},
 figlabel/.style={font=\footnotesize,align=center},
 every picture/.style={line cap=round,line join=round}}
\definecolor{ink}{HTML}{15374F}
\definecolor{teal}{HTML}{086766}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={A proof of the coarea formula for Lipschitz maps between Carnot groups},pdfauthor={Eugene Stepanov, Dario Trevisan}}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\g}{\mathfrak g}
\newcommand{\h}{\mathfrak h}
\newcommand{\fu}{\mathfrak u}
\newcommand{\M}{\mathcal M}
\newcommand{\HH}{\mathcal H}
\newcommand{\SSS}{\mathcal S}
\newcommand{\Leb}{\mathcal L}
\newcommand{\Co}{\mathcal C_{\M}}
\newcommand{\imk}{I_{\M}}
\newcommand{\cc}{C^\infty_c}
\newcommand{\va}{\varphi}
\newcommand{\eps}{\varepsilon}
\newcommand{\push}{_{\#}}
\newcommand{\res}{\mathbin{\vrule height 1.35ex depth 0pt width .08ex\vrule height .08ex depth 0pt width .7ex}}

\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\off}{off}
\DeclareMathOperator{\BCH}{BCH}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\barc}{bar}
\newcommand{\dd}{\,d}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Bt}{\mathsf B_t}
\newcommand{\Ut}{\mathsf U_t}
\newcommand{\dpansu}{D_{\!P}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Bcc}{B^{\rm cc}}
\newcommand{\clB}{\overline B}
\newcommand{\sstep}{\mathsf s}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1}\enspace}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A proof of the coarea formula for Lipschitz maps\\[3pt] between Carnot groups\par}
\medskip
{\large Eugene Stepanov\textsuperscript{1,2} and Dario Trevisan\textsuperscript{1}\par}
\smallskip
{\footnotesize
\textsuperscript{1}Dipartimento di Matematica, Universit\`a di Pisa, Largo Bruno Pontecorvo 5, 56127 Pisa, Italy\\
\textsuperscript{2}St.~Petersburg Branch of the Steklov Mathematical Institute of the Russian Academy of Sciences,\\
St.~Petersburg, Russian Federation and HSE University, Moscow, Russian Federation\par}
\medskip
{\small  \today \par}
\end{center}
\begin{abstract}
We prove the coarea formula for Lipschitz maps between arbitrary Carnot
groups, with either the Hausdorff or the ambient spherical Hausdorff measure on
the fibers. The coarea factor is an explicit function of the Pansu
differential: the Euclidean Jacobian of its Lie algebra map divided by an
isodiametric constant of its kernel. No homogeneous complement to the kernel of
the differential is assumed. The upper inequality is due to Magnani; for the
reverse inequality three ingredients are combined. A first-layer Dorronsoro-type
square function estimate is lifted to all layers by testing relations in a free
nilpotent Lie algebra. For a center-of-mass smoothing, a weighted determinant
identity turns this estimate into an integrable transport defect. Transporting
measures with fixed target labels then produces one positive measure on the
graph of the original map that is dominated by the transported smooth measures
at every sufficiently small scale, and sharp bounds on individual covering sets
give the reverse inequality. We also treat maps defined on Haar measurable
sets, using a controlled continuous interpolation instead of a Carnot-valued
Lipschitz extension theorem.
\end{abstract}
\begin{center}
\fbox{\parbox{0.9\textwidth}{\small\textbf{AI disclaimer.} The text of this
manuscript was fully generated by OpenAI Astra~6.3. The authors are planning to
release a digested version.}}
\end{center}


\section{Introduction}\label{sec:formula}
The classical coarea formula identifies the integral of the Jacobian of a
Lipschitz map with the integral, over the target, of the measures of its level
sets. For maps between Carnot groups the Jacobian is computed from the Pansu
differential, and the level sets are measured in the dimension given by the
difference of the homogeneous dimensions. A basic difficulty is that the kernel
of a surjective homogeneous homomorphism need not admit a complementary
homogeneous subgroup. When no such complement exists, the usual intrinsic-graph construction
over the tangent kernel is unavailable, and the parametrization methods
for split kernels cannot be applied directly. The aim of this paper is to prove the
sharp coarea identity without any splitting hypothesis and without regularity
beyond Lipschitz continuity.

\subsection{Setting and normalization}\label{sec:setting}
Let $G,H$ be Carnot groups with graded Lie algebras $\g=\bigoplus_j V_j$ and
$\h=\bigoplus_j W_j$, topological dimensions $N,n$ and homogeneous dimensions
$Q=\sum_j j\dim V_j$ and $R=\sum_j j\dim W_j$. We extend the layer sequences by
zero beyond the respective steps, and write $\delta_r$ for the dilations in
either group and on either Lie algebra. We fix Euclidean structures on $\g$ and
$\h$ for which the layers are mutually orthogonal, and use exponential
coordinates of the first kind; the associated Lebesgue measures $dp$ and $da$
are Haar measures of $G$ and $H$. We also fix an orientation of $\h$.
Determinants of linear maps from an oriented $n$-dimensional subspace of $\g$
to $\h$ are computed in positively oriented orthonormal bases.

We fix left-invariant homogeneous distances $d$ on $G$ and $d_H$ on $H$
inducing the manifold topologies. All Lipschitz constants refer to these
distances unless another distance is specified.

Suppose $q=Q-R\ge0$. We write $\M^q_d$ for either the Hausdorff measure
$\HH^q_d$ or the spherical Hausdorff measure $\SSS^q_d$. In both cases a
covering set $D$ costs $(\diam_d D)^q$, without a normalization constant; for
$\SSS^q_d$ the covering sets are balls of $G$ (\emph{ambient} balls). Since a
ball of radius $r$ has diameter exactly $2r$ (Lemma~\ref{lem:flat}), open and
closed balls define the same spherical measure. When $q=0$ every nonempty set
costs one, so that $\M^0_d$ is counting measure.

A \emph{graded homomorphism} $L\colon G\to H$ is a Lie group homomorphism
commuting with dilations. Then $T=dL_e\colon\g\to\h$ preserves grades and
$\log L(\exp X)=TX$. If $L$ is onto, $T$ maps each $V_j$ onto $W_j$, so
$K=\ker L=\exp(\ker T)$ is a graded subgroup of homogeneous dimension
$\sum_j j(\dim V_j-\dim W_j)=q$. We write $\lambda_K$ for the Euclidean volume
of $\ker T$ transported to $K$ by the exponential map; it is a Haar measure of
$K$.

\begin{definition}[Isodiametric constants and coarea factor]\label{def:factor}
For a graded subgroup $K$ of $G$ put
\begin{align}
 I_{\HH}(K)&=\sup\{\lambda_K(C):C\subset K\text{ compact},\ \diam_d C\le1\},\notag\\
 I_{\SSS}(K)&=\sup\{\lambda_K(K\cap B):B\text{ closed ball of }G,\ \diam_d B\le1\},
 \label{eq:I}
\end{align}
with $\imk(\{e\})=1$. For a graded homomorphism $L\colon G\to H$ with $T=dL_e$
define the \emph{coarea factor}
\begin{equation}\label{eq:factor}
 \Co(L)=
 \begin{cases}
 J_n(T)/\imk(\ker L),&L\text{ onto},\\
 0,&\text{otherwise},
 \end{cases}
 \qquad J_n(T)=\sqrt{\det(TT^*)}.
\end{equation}
\end{definition}

All target layers enter $J_n(T)$. The constants~\eqref{eq:I} are computed with
the \emph{ambient} distance $d$; in particular, $I_{\SSS}(K)$ is in general
not the volume of a centered intrinsic ball of $K$. Products of a vanishing
coarea factor with an infinite weight are interpreted as zero.

\subsection{Main result}
For a map $F$ defined near $p$ we use the blow-ups
$F^{p,r}(u)=\delta_{1/r}\big(F(p)^{-1}F(p\delta_r u)\big)$; see~\eqref{eq:blow}.
By Pansu's theorem~\cite{Pan} (see Section~\ref{sec:diff}), for a Lipschitz map
and almost every $p$ they converge locally uniformly to a graded homomorphism
$\dpansu F_p$, the \emph{Pansu differential} of $F$ at $p$.

\begin{theorem}\label{thm:main}
Let $\Omega\subset G$ be open, $F\colon\Omega\to H$ Lipschitz and
$b\colon\Omega\to[0,\infty]$ Borel.
\begin{enumerate}
\item[(i)] If $Q\ge R$, then $a\mapsto\int_{F^{-1}(a)}b\dd\M^q_d$ is
measurable for the completed Haar measure of $H$, and
\begin{equation}\label{eq:main}
 \displaystyle
 \int_H\int_{F^{-1}(a)} b(p)\dd\M^q_d(p)\dd a
 =\int_{\Omega} b(p)\,\Co(\dpansu F_p)\dd p ,
\end{equation}
where $\Co(\dpansu F_p)$ is set to zero on the null set on which the Pansu
differential does not exist.
\item[(ii)] If $Q<R$, then $F(\Omega)$ is Haar-null.
\end{enumerate}
\end{theorem}

\begin{remark}[Normalizations]\label{rem:normalization}
Replacing $dp,da$ by $\alpha\,dp,\gamma\,da$ multiplies the factor by
$\gamma/\alpha$, and multiplying the fiber measure by a constant multiplies the
factor by the same constant. For instance, if the same diameter convention is
used for $\M^Q_d$ on $G$, for $\M^R_{d_H}$ on $H$ and for $\M^q_d$ on the
fibers, then by Lemma~\ref{lem:flat} the factor of an epimorphism $L$ becomes
\[
 \frac{J_n(T)\,\imk(G)}{\imk(H)\,\imk(\ker L)},
\]
where $\imk(H)$ is computed in $H$ with $d_H$. The case $H=\{e\}$ is
Lemma~\ref{lem:flat} with $K=G$, and a trivial source causes no difficulty; from
now on both groups are nontrivial. Theorem~\ref{thm:subset} in
Appendix~\ref{app:subset} extends~\eqref{eq:main} to Lipschitz maps defined on
Haar measurable sets.
\end{remark}

\subsection{Relation to previous work}
Pansu's differentiability theorem~\cite{Pan} and its extension to measurable
domains by Magnani~\cite{MagArea} provide the differential used
in~\eqref{eq:main}. Magnani's general coarea inequality~\cite[Theorem~2.6]{Mag}
gives the upper inequality for arbitrary Carnot source and target; the problem is
to prove the matching lower bound with the same factor. In equal homogeneous
dimension the identity is a counting formula, consistent with the area formula
of~\cite{MagArea}.

For real-valued Lipschitz maps on stratified groups the coarea formula with
spherical measure on the level sets was established in~\cite{MagScalar}.
Magnani~\cite{MagNote} obtained a coarea formula for maps from the first
Heisenberg group to $\R^2$ that are Lipschitz with respect to the Euclidean
structure, and~\cite{MagNonhor} treats Riemannian Lipschitz maps on stratified
groups. In~\cite{MagImplies} the coarea formula is derived from an area-type
formula and proved for sub-Riemannian Lipschitz maps $\mathbb H^n\to\R^k$ with
$1\le k\le n$. For maps $\mathbb H^1\to\R^2$ of class $C^{1,\alpha}_H$,
Kozhevnikov~\cite{Koz} and Magnani with the authors \cite{MST} obtained
coarea formulas by geometric and by rough-path methods, respectively; their work
also describes individual level sets, a stronger geometric statement than the
averaged identity considered here. Antonelli and Young~\cite[Theorem~1.1]{AY}
proved the coarea formula for Lipschitz maps $\mathbb H^n\to\R^{2n}$, through a
symplectic area for $\frac12$-H\"older curves combined with quantitative affine
approximation. Their result is a case of Theorem~\ref{thm:main} with a Euclidean
target (see Appendix~\ref{app:audit}), obtained by an argument independent of
ours.

For nonabelian targets, Karmanova and Vodopyanov~\cite{KV} treated sufficiently
smooth contact mappings of Carnot manifolds. Corni~\cite{Corni} proved a reverse
coarea-type inequality for continuously Pansu differentiable maps with
everywhere surjective differential and uniformly lower Ahlfors regular level
sets. Julia, Nicolussi Golo and Vittone~\cite{JNV,JNVLip} developed coarea
formulas in the framework of intrinsic rectifiability, including Lipschitz
functions on rectifiable sets of Heisenberg groups. Basalaev~\cite{Basalaev}
studied coarea inequalities for compositions of Lipschitz maps with projections
along horizontal vector fields, and Karmanova~\cite{Kar} studied coarea formulas
for noncontact mappings of Carnot groups. These results have hypotheses or fiber
geometries different from those of Theorem~\ref{thm:main}. Our argument handles
the nonsplit case by transporting measures rather than by parametrizing the
rough fibers. The distinction between Hausdorff and spherical measure matters
here; see Rigot~\cite{Rigot} on the isodiametric problem in Carnot groups.

\subsection{Strategy of the proof}\label{sec:strategy}
For Borel $B\subset\Omega$ write $\mu_F(B)$ for the left-hand side
of~\eqref{eq:main} with $b=\ind_B$. The upper bound
$\mu_F(B)\le\int_B\Co(\dpansu F_p)\dd p$ is Magnani's inequality; for
completeness Section~\ref{sec:upper} proves it in our normalization, together
with the differentiability and calibration facts we need. The main issue is the
reverse inequality.

On a compact set on which the blow-ups converge uniformly we choose a graded
$n$-plane $P\subset\g$ on which $T_p=d(\dpansu F_p)_e$ has positive determinant
$\Delta(p)$; no closure of $P$ under brackets is required. We construct a
measure of density $\Delta$ on this set and compare its conditional measures on
the fibers with fine covers. The argument has three parts, summarized in Figure~\ref{fig:roadmap}.
\begin{enumerate}
\item \emph{Square function estimates}
(Sections~\ref{sec:scalar}--\ref{sec:smooth}). For a center-of-mass smoothing
$F_t$ of $F$, the normalized time derivative $\Ut$ and the off-grade part of the
normalized spatial derivative $\Bt$ are bounded by a first-layer Dorronsoro
$\beta$-number, and are therefore square integrable for $dp\,dt/t$. The scalar
estimate belongs to Dorronsoro's theory~\cite{Dor}; see F\"assler and
Orponen~\cite{FO} for Heisenberg groups and Ryoo~\cite{Ryoo} for Carnot groups.
We prove the case we need. The passage from the first layer to all layers uses
relations in a free nilpotent Lie algebra.
\item \emph{Transport with an integrable defect}
(Sections~\ref{sec:local}--\ref{sec:transport}). On a shrinking neighborhood of
the compact set, the selected minor $J_t$ of $F_t$ satisfies
$\partial_tJ_t+\diver(J_tV_t)=\Gamma_t$ for a velocity field $V_t$ that keeps the
smoothed labels fixed. In each bracket term of $\Gamma_t$ the number of columns
of some weight exceeds the dimension of the corresponding target layer. This
cancellation gives $|\Gamma_t|\le Ct^{-1}|\Ut|\,|\off\Bt|$, which is integrable
for $dp\,dt$.
\item \emph{Domination at all scales}
(Sections~\ref{sec:sharp}--\ref{sec:finish}). Transporting graph measures from
time $t$ to time $0$ yields one positive measure on the graph of $F$ that is
dominated, simultaneously at every small dyadic scale, by transported smooth
measures. Sharp bounds for individual cover members follow from a compactness
argument in which only Euclidean volumes of compact projections pass to the
limit; the determinant of the projection cancels the choice of $P$ exactly.
Since a single integrable error is used at all scales, no error accumulates over
a fine cover.
\end{enumerate}
The proof uses basic nilpotent Lie theory, horizontal reachability, equivalence
of homogeneous distances, Lebesgue differentiation for doubling measures,
elementary measure theory, smooth flows and changes of variables. We prove the
properties of the center of mass that we use (cf.~\cite[\S3]{KMX}). The main
argument does not use the cited coarea theorems, rectifiability of the fibers,
or topological properties of the fibers. Appendix~\ref{app:split} gives an
independent check in the split case, Appendix~\ref{app:subset} proves the
extension to measurable domains, and Appendix~\ref{app:audit} discusses
examples.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[node distance=6mm and 8mm]
\node[flowbox,text width=35mm] (scalar) {Scalar square estimate\\Section~\ref{sec:scalar}};
\node[important,text width=35mm,right=of scalar] (lift) {Quantitative lift\\Section~\ref{sec:lift}};
\node[flowbox,text width=38mm,at={($(scalar.south)!0.5!(lift.south)+(0,-9mm)$)},anchor=north] (smooth) {Normalized smoothing\\Section~\ref{sec:smooth}};
\node[important,text width=36mm,right=of smooth] (defect) {Integrable defect\\Section~\ref{sec:transport}};
\node[important,text width=38mm,below=of defect] (common) {Common graph measure\\Section~\ref{sec:transport}};
\node[flowbox,text width=38mm,below=of smooth] (cover) {Sharp cover estimate\\Section~\ref{sec:sharp}};
\node[flowbox,text width=65mm,at={($(cover.south)!0.5!(common.south)+(0,-9mm)$)},anchor=north] (final) {Local reverse inequality\\Proposition~\ref{prop:localreverse}};
\draw[flowarrow] (scalar.south) -- (smooth.north west);
\draw[flowarrow] (lift.south) -- (smooth.north east);
\draw[flowarrow] (smooth)--(defect); \draw[flowarrow] (defect)--(common);
\draw[flowarrow] (smooth)--(cover);
\draw[flowarrow] (cover.south)--(final.north west); \draw[flowarrow] (common.south)--(final.north east);
\end{tikzpicture}
\caption{Proof dependencies. The scalar square estimate and quantitative lift are independent inputs to the normalized smoothing estimate. The two lower branches meet in the local reverse inequality. The upper coarea inequality and flat calibration are proved separately in Section~\ref{sec:upper}.}
\label{fig:roadmap}
\end{figure}

\subsection{Notation}\label{sec:notation}
Constants $C$ may change from line to line; unless indicated otherwise they
depend only on the fixed data (groups, coordinate structures, distances,
kernels, the compact piece $E$ and the Lipschitz constant). The symbol $o(1)$
denotes a quantity tending to zero uniformly in all other variables.
Table~\ref{tab:notation} lists the main symbols.

\begin{table}[ht]
\centering\small
\caption{Main notation.}\label{tab:notation}
\begin{tabular}{@{}>{$}l<{$}p{0.60\textwidth}l@{}}
\toprule
\text{Symbol} & Meaning & Introduced\\
\midrule
V_j,\ W_j & layers of $\g,\h$; $N,n$ and $Q,R$ are the topological and homogeneous dimensions, $q=Q-R$ & \S\ref{sec:setting}\\
h_G,\ h_H & first-layer components of $\log$ (additive homomorphisms) & \S\ref{sec:upper}\\
\M^q_d,\ \imk,\ \Co,\ J_n & fiber measure, isodiametric constant, coarea factor, Euclidean Jacobian & Def.~\ref{def:factor}\\
F^{p,r},\ L_p,\ T_p & blow-up, Pansu differential $\dpansu F_p$, its Lie algebra map & \eqref{eq:blow}\\
\mu_F & $B\mapsto\int_H\M^q_d(B\cap F^{-1}(a))\dd a$ & \S\ref{sec:strategy}\\
\Bcc_A,\ \beta_A(g;p,t) & CC ball about $e$; first-layer $\beta$-number & \eqref{eq:beta}\\
F_t,\ \Bt,\ \Ut,\ \off & smoothing, normalized derivatives, off-grade blocks & \S\ref{sec:smooth}\\
E,\ P,\ \Delta,\ j_P,\ c_P,\ C_E & compact piece, graded plane, minor, projection factor & \S\ref{sec:local}\\
\rho,\ \chi_t,\ \zeta_t & distance to $E$ and cutoffs & \S\ref{sec:cutoffs}\\
J_t,\ V_t,\ \Gamma_t,\ R_t & minor of $F_t$, transport field, bracket defect, residual & \S\ref{sec:transport}\\
\Phi_{s,t},\ \Phi_{0,t} & flow of $V$ and its endpoint map & Lemma~\ref{lem:end}\\
M_t,\ N_\delta & graph measures and the common dominated measure & \S\ref{sec:graph}\\
\kappa_{t,a},\ \nu_{\delta,a} & conditional measures on fibers & \S\S\ref{sec:sharp}--\ref{sec:finish}\\
\bottomrule
\end{tabular}
\end{table}

\section{Tangents, flat measure and the upper bound}\label{sec:upper}
In exponential coordinates the group law is triangular with respect to the
grading: the grade-$j$ component of $\log(xy)$ is the sum of the grade-$j$
components of $\log x$ and $\log y$ plus a polynomial in their components of
lower grade. In particular, left and right translations preserve Lebesgue
measure, and left-invariant and right-invariant vector fields have zero
divergence. We write $h_G,h_H$ for the first-layer components of the logarithms.
They are homomorphisms onto the additive groups $V_1,W_1$, and they are
Lipschitz, since for instance $|h_H(z)|\le C\,d_H(e,z)$ by homogeneity. For
analytic arguments we also use the Carnot--Carath\'eodory (CC) distances
$d_{\rm cc}$ defined by the Euclidean norms of the first layers, with balls
$\Bcc_A=\{x:d_{\rm cc}(e,x)<A\}$. The distance in every diameter and covering
cost remains $d$.

\subsection{Pansu differentiability}\label{sec:diff}
For $p\in\Omega$ and $r>0$ put
\begin{equation}\label{eq:blow}
 F^{p,r}(u)=\delta_{1/r}\big(F(p)^{-1}F(p\delta_r u)\big),
 \qquad u\in\delta_{1/r}(p^{-1}\Omega).
\end{equation}
At almost every $p$ these maps converge locally uniformly as $r\downarrow0$ to
a graded homomorphism $L_p=\dpansu F_p$ by Pansu's theorem~\cite{Pan}. We
recall the argument in the form used later; it is reused in
Appendix~\ref{app:subset}.

\step{Horizontal curves.} A Lipschitz curve in a Carnot group is horizontal with
bounded speed. Indeed, on a compact range its logarithmic coordinates are
Lipschitz, because the grade-$j$ components of the logarithms of its increments
are $O(|\Delta t|^j)$ and multiplication is smooth. At points where the
coordinates are differentiable, the left-trivialized velocity therefore has no
component outside the first layer, and its first-layer part is the derivative of
the first-layer coordinate. Conversely, a bounded horizontal control and an
initial point determine a unique curve, by successive integration in the layers.

\step{Identification of blow-up limits.} Fix an orthonormal basis
$X_1,\dots,X_{\dim V_1}$ of $V_1$, also regarded as left-invariant vector
fields. For $f=h_H\circ F$ the distributional derivatives $X_if$ are locally
bounded, by differentiation along horizontal lines and Fubini's theorem in flow
coordinates. Let $p$ be a common Lebesgue point of the $X_if$, and define the
linear map $D\colon V_1\to W_1$ by $DX_i=X_if(p)$. By the equi-Lipschitz bound,
properness and exhaustion, every sequence $r_k\downarrow0$ has a subsequence
along which $F^{p,r_k}$ converges locally uniformly on $G$; let $\widetilde L$
be such a limit. Since
\[
 X_i(h_H\circ F^{p,r})(u)=(X_i f)(p\delta_r u)\longrightarrow D X_i
 \quad\text{in }L^1_{\rm loc},
\]
we get $h_H\circ\widetilde L=D h_G$: the difference vanishes at $e$ and is
annihilated distributionally by all $X_i$, hence by their brackets and by the
whole left-invariant frame, so it is constant. Now let $\gamma$ be a horizontal
curve from $e$ with control $\xi$, and let $x\in G$. The curves
$s\mapsto\widetilde L(x)^{-1}\widetilde L(x\gamma(s))$ and
$s\mapsto\widetilde L(\gamma(s))$ start at $e$ and, by the previous identity,
have the same horizontal control $D\xi$; by uniqueness they coincide. Since every
point is reached by a horizontal curve from $e$, we obtain
$\widetilde L(xy)=\widetilde L(x)\widetilde L(y)$. This homomorphism maps
$\exp X$ to $\exp(DX)$ for $X\in V_1$, so it is graded and uniquely determined
by $D$. Hence the whole family $F^{p,r}$ converges.

\step{Measurability and bounds.} The differential is measurable, for instance
as a pointwise limit on a basis in exponential coordinates. If $X\in V_j$ is a
unit vector, then $d_H(e,\exp T_pX)\le\operatorname{Lip}(F)\,d(e,\exp X)$, and
equivalence with a homogeneous gauge bounds $|T_pX|$. Thus $T_p$ is bounded in
terms of $\operatorname{Lip}(F)$ and the fixed structures.

\subsection{Calibration on graded subgroups}
\begin{lemma}\label{lem:flat}
Let $K$ be a graded subgroup of $G$ of homogeneous dimension $s$, with Haar
measure $\lambda_K$ as in Section~\ref{sec:setting}. Then
\begin{equation}\label{eq:cal}
 \M^s_d\res K=\imk(K)^{-1}\lambda_K .
\end{equation}
Moreover, every ball of $G$ of radius $r$ has $d$-diameter $2r$, and on the
closed family of graded Lie subalgebras of $\g$ with prescribed layer dimensions
the function $\log K\mapsto\imk(K)$ is continuous, bounded, and bounded away
from zero.
\end{lemma}

\begin{proof}
\emph{Diameter of balls.}\enspace This statement concerns $G$ only. If
$X\in V_1$ and $d(e,\exp X)=1$, then for every center $c$
\[
 d\big(c\exp(-rX),c\exp(rX)\big)=d\big(e,\exp(2rX)\big)=2r,
\]
because $\exp(2rX)=\delta_{2r}\exp X$. Hence every closed ball of radius $r$
has diameter $2r$, and so does the open ball, by taking radii increasing to
$r$. In particular, open and closed balls define the same spherical measure.

\step{Scaling.} The calibration and continuity assertions are immediate for
$s=0$, so let $s>0$. Dilations satisfy $\lambda_K(\delta_r C)=r^s\lambda_K(C)$,
and the balls of the metric space $(K,d|_K)$ satisfy
$\lambda_K(K\cap\clB(x,r))=c_Kr^s$ for $x\in K$, with $0<c_K<\infty$. Moreover
$0<\imk(K)<\infty$, by compactness of closed bounded sets and translation in
$K$.

\step{Lower bound for $\M^s_d$.} Let $D\subset G$ have diameter $r>0$. The
closure of $D\cap K$ is a compact subset of $K$ of diameter at most $r$, so its
image under $\delta_{1/r}$ is admissible in~\eqref{eq:I}, and the outer measure
of $D\cap K$ is at most $\imk(K)r^s$. In the spherical case, $\delta_{1/r}$ maps
$K\cap B$ to $K\cap\delta_{1/r}B$, where $\delta_{1/r}B$ is a ball of
diameter one. Summing over a cover gives $\lambda_K\le\imk(K)\,\M^s_d$ on $K$.

\step{Null sets.} If $\lambda_K(Z)=0$, then $\SSS^s_d(Z)=0$, hence also
$\HH^s_d(Z)=0$. Indeed, enclose $Z$ in a relatively open set $U\subset K$ with
$\lambda_K(U)<\eps$, cover $Z$ by balls of $(K,d|_K)$ contained in $U$ with
arbitrarily small radii, and use the $5r$-covering lemma to extract a disjoint
subfamily $\{B_K(x_i,r_i)\}$ such that the balls $B_K(x_i,5r_i)$ cover $Z$. Then
$c_K\sum_ir_i^s\le\eps$, and the ambient balls $B(x_i,5r_i)$ cover $Z$ at cost
$\sum_i(10r_i)^s\le10^s\eps/c_K$.

\step{Upper bound for $\M^s_d$.} Choose a compact competitor $C$
in~\eqref{eq:I} with $c=\lambda_K(C)>0$ arbitrarily close to $\imk(K)$; in the
spherical case $C=K\cap B$ for a closed ball $B$. Translating within $K$ we may
assume $e\in C$ (translation by $k\in K$ turns $K\cap B$ into $K\cap k^{-1}B$).
Let $A\subset K$ be bounded and Borel, let $U\supset A$ be bounded and relatively
open in $K$, and fix a cutoff $\eta_0>0$. Consider the copies $x\delta_rC\subset U$
with $x\in A$ and $0<r<\eta_0$. Choose a disjoint sequence $x_i\delta_{r_i}C$
greedily: at each step the scale is at least half the supremum of the scales of
copies disjoint from those already chosen. Then $c\sum_ir_i^s\le\lambda_K(U)$, so
$r_i\to0$ unless the selection stops. Let $x\in A$ lie in no chosen copy. Since
the chosen copies are closed, for each $m$ some copy $x\delta_\rho C$ is disjoint
from the first $m$ of them; as the chosen scales tend to zero, this copy meets a
later chosen copy $x_i\delta_{r_i}C$ with $r_i\ge\rho/2$. As $e\in C$ and
$\diam C\le1$, this gives $d(x,x_i)\le\rho+r_i\le3r_i$. Hence the missed points
lie in the union of the intrinsic balls $B_K(x_i,3r_i)$, $i>m$, for every $m$, a
set of $\lambda_K$-measure at most $c_K3^s\sum_{i>m}r_i^s\to0$; if the selection
stops, there are no missed points. By the previous step the missed points are
$\M^s_d$-null. Each chosen copy has diameter at most $r_i<\eta_0$, and in the
spherical case it lies in the ambient ball $x_i\delta_{r_i}B$ of diameter at most
$r_i$. Hence the content of $A$ with cutoff $\eta_0$ is at most $\lambda_K(U)/c$.
Letting $\eta_0\downarrow0$, using outer regularity, letting
$c\uparrow\imk(K)$ and exhausting proves~\eqref{eq:cal}.

\step{Continuity.} Let $\log K_i\to\log K$ in the product of the layer
Grassmannians, and choose orthogonal maps $O_i$ of the layers, tending to the
identity, with $O_i(\log K)=\log K_i$. In logarithmic coordinates they carry
$\lambda_K$ to $\lambda_{K_i}$. Moving a fixed competitor of $K$ by $O_i$
increases its diameter by $o(1)$, or places it in the original ball enlarged by
$o(1)$; a dilation about $e$ by a factor tending to one then gives
$\liminf_i\imk(K_i)\ge\imk(K)$. Conversely, translate nearly optimal competitors
of $K_i$ so that they contain $e$, and pass to a Hausdorff convergent
subsequence, together with the bounded centers and radii of the balls in the
spherical case. Moving back by $O_i^{-1}$ does not change the limit, which is a
compact subset of $K$ that is admissible, or contained in an admissible ball.
Since the volume of compact sets is upper semicontinuous under Hausdorff
convergence, $\limsup_i\imk(K_i)\le\imk(K)$. The family of graded subalgebras
with given layer dimensions is closed in a compact product of Grassmannians, so
continuity gives the uniform bounds.
\end{proof}

\subsection{The flat coarea identity}
Let $L$ be a graded epimorphism with $T=dL_e$. Since $\log L(\exp X)=TX$, the
fiber $L^{-1}(a)$ is the image under $\exp$ of the affine plane
$T^{-1}(\log a)=X+\ker T$. Left translation by $\exp X$ carries $\lambda_K$ to
the induced Euclidean measure on this plane: in kernel coordinates it is the map
$Y\mapsto\BCH(X,Y)-X$, which takes values in $\ker T$ because
$T\BCH(X,Y)=\BCH(TX,0)=TX$, and which is triangular with identity diagonal
blocks. The linear coarea formula and~\eqref{eq:cal} therefore give, for Borel
$B\subset G$,
\begin{equation}\label{eq:flat}
 \int_H\M^q_d(B\cap L^{-1}(a))\dd a=\Co(L)\,|B|.
\end{equation}
If $L$ is not onto, its image lies in a proper subspace in logarithmic
coordinates, so both sides vanish. By Lemma~\ref{lem:flat}, $\Co$ is continuous
on the set of graded epimorphisms. Since the layer dimensions of the kernel are
fixed there, $\imk$ is uniformly bounded below, and $J_n(T)\to0$ at a loss of
rank. Hence $\Co$, extended by zero, is continuous on the space of graded
homomorphisms, and $p\mapsto\Co(L_p)$ is measurable and bounded.

\subsection{The upper inequality}
\begin{proposition}\label{prop:upper}
For Borel $B\subset\Omega$ the function $a\mapsto\M^q_d(B\cap F^{-1}(a))$ is
measurable for the completed Haar measure, $\mu_F$ is a Borel measure on
$\Omega$, and
\begin{equation}\label{eq:upper}
 \mu_F(B)\le\int_B\Co(L_p)\dd p .
\end{equation}
In particular, $\mu_F$ vanishes on Haar-null sets and on the set where $L_p$ is
not onto.
\end{proposition}

\begin{proof}
\emph{Contents.}\enspace Write $\M_\rho^q$ for the content with strict diameter
cutoff $\rho$: covers by sets of diameter less than $\rho$, by balls in the
spherical case, with cost one for each nonempty set when $q=0$. On a compact set
this is the infimum over finite open covers: each member can be enlarged
slightly at a summably small extra cost, and compactness gives a finite
subcover. Consequently, for compact $C\subset\Omega$, the content of
$C\cap F^{-1}(a)$ is upper semicontinuous in $a$, even when the map on $C$ varies
uniformly, because a finite open cover of the limit fiber covers all nearby
fibers. Letting the cutoff decrease gives measurability on compact sets.

\step{Null sets.} Let $Z\subset\Omega$ be Haar-null. By Lemma~\ref{lem:flat} for
$K=G$, for each $k$ there are balls of diameters $r_i<1/k$ covering $Z$ with
$\sum_ir_i^Q<2^{-k}$. For each ball that meets $Z$ choose $z_i$ in the
intersection. This ball contributes to the content of the fiber over $a$ at most
$r_i^q\ind_{\clB_H(F(z_i),\operatorname{Lip}(F)r_i)}(a)$, and the sum $g_k$ of
these functions satisfies $\int_Hg_k\le C2^{-k}$. Hence $g_k\to0$ almost
everywhere, and
$\M^q_d(Z\cap F^{-1}(a))=\lim_k\M^q_{1/k}(Z\cap F^{-1}(a))\le\liminf_kg_k(a)=0$
for almost every $a$. Exhausting a Borel set by an increasing sequence of compact
subsets up to a null set gives the measurability assertion and the countable
additivity of $\mu_F$.

\step{Blow-up bound.} Let $B_1$ be the closed unit $d$-ball about $e$, and let
$p$ be a point of differentiability. By upper semicontinuity, the reverse Fatou
lemma and~\eqref{eq:flat},
\[
 \limsup_{r\downarrow0}\int_H\M_1^q(B_1\cap(F^{p,r})^{-1}(a))\dd a
 \le\int_H\M_1^q(B_1\cap L_p^{-1}(a))\dd a\le\Co(L_p)\,|B_1| ;
\]
a finite cover of $B_1$ at cutoff one provides a constant majorant on a fixed
bounded set of labels, outside of which the functions vanish. Let $r<\rho$ and
$B=\clB(p,r)\subset\Omega$. The substitutions $x=p\delta_ru$ and
$a=F(p)\delta_ra'$, with $da=r^R\,da'$, give
\[
 \M^q_\rho(B\cap F^{-1}(a))=r^q\M^q_{\rho/r}\big(B_1\cap(F^{p,r})^{-1}(a')\big)
 \le r^q\M^q_1\big(B_1\cap(F^{p,r})^{-1}(a')\big).
\]
Call $p$ \emph{good} if it is a point of differentiability and a Lebesgue
point of $x\mapsto\Co(L_x)$; almost every point is good. If $p$ is good, then for all
$\rho,\eps>0$ and all sufficiently small $r<\rho$,
\[
 \int_H\M^q_\rho(B\cap F^{-1}(a))\dd a
 \le r^Q\int_H\M_1^q(B_1\cap(F^{p,r})^{-1}(a))\dd a
 \le\int_B(\Co(L_x)+2\eps)\dd x .
\]

\step{Covering.} Let $U\subset\Omega$ be bounded and open, and apply the greedy
selection from the proof of Lemma~\ref{lem:flat} to the closed balls
$\clB(p,r)\subset U$ centered at good points $p$, with $r$ small enough for the
previous estimate. This gives a disjoint sequence of such balls covering almost
all of $U$. Indeed, a good point that is missed admits arbitrarily small
admissible balls disjoint from any finite initial family, so it lies in the
union of the threefold enlargements of the later selected balls, whose volume
tends to zero by volume scaling. On almost every fiber the
uncovered null set has zero measure, by the second step, so the content of
$U\cap F^{-1}(a)$ is at most the sum of the contents over the balls. Let $\rho$
decrease to zero along a sequence; the ball families may depend on $\rho$. By
Fatou's lemma, and then letting $\eps\downarrow0$, we obtain~\eqref{eq:upper}
for $U$. Outer regularity of the locally finite measure $\mu_F$ gives it for
Borel sets.

\step{The case $Q<R$.} Bounded subsets of $G$ have finite $\HH^Q_d$ measure,
hence zero $\HH^R_d$ measure. Since $F$ is Lipschitz,
$\HH^R_{d_H}(F(\Omega))=0$, and~\eqref{eq:cal} in $H$ shows that $F(\Omega)$ is
Haar-null.
\end{proof}

\section{A scalar square-function estimate}\label{sec:scalar}
We give a short proof of the first-order Dorronsoro estimate needed below. It
corresponds to order one and integrability exponents $p=q=2$ in the Dorronsoro
theorem for Carnot groups~\cite[Theorem~22, inequality~(8)]{Ryoo}; for order one the
approximating polynomials there are affine in the horizontal coordinates. For
$A>0$ and a function $g$ with values in a Euclidean space set
\begin{equation}\label{eq:beta}
 \beta_A(g;p,t)^2=
 \inf_{a,D}\frac1{|\Bcc_A|}
 \int_{\Bcc_A}\left|
 \frac{g(p\delta_t u)-g(p)}{t}-a-Dh_G(u)
 \right|^2\dd u ,
\end{equation}
where $a$ ranges over vectors and $D$ over linear maps on $V_1$.

\begin{lemma}\label{lem:scalar}
For each $A>0$ there is $C_A$ such that, for every compactly supported
CC-Lipschitz function $g$ on $G$ with values in a Euclidean space,
\begin{equation}\label{eq:scalar}
 \int_0^\infty\!\int_G\beta_A(g;p,t)^2\dd p\,\frac{dt}{t}
 \le C_A\sum_i\|X_i g\|_2^2 .
\end{equation}
If $g$ is locally Lipschitz on $\Omega$ and $K_0\Subset\Omega$, the integral
over $K_0\times(0,t_0)$ is finite for sufficiently small $t_0>0$.
\end{lemma}

\begin{proof}
For a kernel $k\in\cc(G)$ put $k_t(u)=t^{-Q}k(\delta_{1/t}u)$ and
\[
 T_t^k g(p)=\int g(p\delta_t u)k(u)\dd u=\int g(pw)k_t(w)\dd w .
\]

\step{Step 1: almost orthogonality.} If $\int k=0$, then
\begin{equation}\label{eq:TT}
 \int_0^\infty\|T_t^k h\|_2^2\,\frac{dt}{t}\le C_k\|h\|_2^2 .
\end{equation}
Indeed, $T_t^k(T_s^k)^*$ acts by $h\mapsto\int h(pw)L_{t,s}(w)\dd w$ with
\[
 L_{t,s}(w)=\int\big(k_t(wv)-k_t(w)\big)\overline{k_s(v)}\dd v ,
\]
where we subtracted $k_t(w)\int\overline{k_s}=0$. For $s\le t$ substitute
$w=\delta_t z$ and $v=\delta_s y$: the $L^1$ norm of
$w\mapsto k_t(wv)-k_t(w)$ equals $\int|k(z\delta_{s/t}y)-k(z)|\dd z\le Cs/t$,
uniformly for $y\in\supp k$, because the functions $z\mapsto k(z\delta_by)$,
$0\le b\le1$, have common compact support and bounded $b$-derivative, and
$\delta_0y=e$. By invariance and adjoints,
$\|T_t^k(T_s^k)^*\|_{2\to2}\le C\min(s/t,t/s)$. The operator
$\mathcal Th=(T_t^kh)_t$ with values in $L^2(dt/t;L^2(G))$ is bounded when $t$
is restricted to a compact interval of $(0,\infty)$, by the elementary $L^1$
bound for its kernel. The Schur test applied to the operator-valued kernel of
$\mathcal T\mathcal T^*$, whose norm has integral at most $2C$ against $ds/s$,
bounds $\|\mathcal T\|^2$ by $2C$ uniformly in the interval, and exhaustion
gives~\eqref{eq:TT}.

\step{Step 2: cancellation.} If $\psi\in\cc(G)$ annihilates $1$ and every
component of $h_G$, then
\begin{equation}\label{eq:cancel}
 \int_0^\infty\|t^{-1}T_t^\psi g\|_2^2\,\frac{dt}{t}
 \le C_\psi\sum_i\|X_i g\|_2^2 .
\end{equation}
Since $\int\psi=0$, $\psi$ is the Euclidean divergence of a smooth compactly
supported vector field: subtract from $\psi$ a unit-integral bump in the first
variable times the marginal of $\psi$ in the remaining variables; the difference
has a compactly supported primitive in the first variable; iterate with the
marginal, keeping the earlier bump factors, until the last total integral, which
is zero. Write the field in a left-invariant frame. Since left-invariant fields
are divergence free, the divergence is the sum of the frame derivatives of the
coefficients. Expanding each higher-layer frame field as a linear combination of
iterated brackets of the $X_i$, and these as words in the $X_i$, and grouping by
the first letter, we obtain $\psi=\sum_iX_ik_i$ with $k_i\in\cc(G)$. Testing
against the first-layer coordinates and using $X_ih_G^j=\delta_{ij}$ gives
$\int k_j=-\int\psi\,h_G^j=0$ for each $j$. Since
$p\delta_t(u\exp(sX_i))=p\delta_tu\exp(tsX_i)$, integration by parts in $u$
gives $t^{-1}T_t^\psi g=-\sum_iT_t^{k_i}(X_ig)$; this holds for weak horizontal
derivatives by a change of variables. Now apply~\eqref{eq:TT}.

\step{Step 3: smoothing errors.} Choose a nonnegative inversion-symmetric
$\va\in\cc(G)$ with $\int\va=1$ and put $g_t=T_t^\va g$. Then
$(g_{t/2}-g_t)/t=t^{-1}T_t^{\va_{1/2}-\va}g$ and $tX_iX_jg_t=t^{-1}T_t^{\psi_{ij}}g$,
where $\psi_{ij}$ is obtained from $\va$ by two right-invariant horizontal
derivatives: differentiating $\va_t(p^{-1}y)$ twice in $p$ produces such
derivatives of the fixed kernel with a factor $t^{-2}$. Both kernels annihilate
$1$ and $h_G$: the first because $\int\va h_G=0$ by inversion symmetry, the
second by integration by parts, since right-invariant fields are divergence free
and $h_G$ is affine along them. By~\eqref{eq:cancel}, telescoping
$g-g_t=\sum_{\ell\ge0}(g_{2^{-\ell-1}t}-g_{2^{-\ell}t})$ in $L^2(dp)$ and
Minkowski's inequality with the factors $2^{-\ell}$ that come from the scale
invariance of $dt/t$, we get
\begin{equation}\label{eq:smerr}
 \int_0^\infty\left(t^{-2}\|g-g_t\|_2^2+
 t^2\sum_{i,j}\|X_iX_jg_t\|_2^2\right)\frac{dt}{t}
 \le C\sum_i\|X_i g\|_2^2 .
\end{equation}
Here finite telescoping sums are estimated first; Fatou's lemma and the
approximate identity property complete the argument.

\step{Step 4: Taylor expansion along horizontal paths.} Fix $u\in\Bcc_A$ and
choose a horizontal path $\gamma\colon[0,1]\to G$ from $e$ to $u$ whose control
$\xi$ satisfies $|\xi|\le A+1$. For smooth $v$ and $p_s=p\delta_t\gamma(s)$, two integrations
along the path give
\[
 v(p\delta_t u)-v(p)-t\sum_i (X_i v)(p)\,h_G(u)_i
 =t^2\sum_{i,j}\int_0^1\!\int_0^s
 \xi_i(s)\xi_j(s')(X_jX_i v)(p_{s'})\dd s'\dd s .
\]
Since $p\mapsto p_{s'}$ is a right translation, Minkowski's inequality bounds
the $L^2(dp)$ norm of the right-hand side by
\[
 C_At^2\sum_{i,j}\|X_jX_iv\|_2 .
\]
Take $v=g_t$, and use in~\eqref{eq:beta} the affine fit with intercept
$(g_t(p)-g(p))/t$ and slope $(X_ig_t(p))_i$. The remaining error,
$t^{-1}(g-g_t)(p\delta_tu)$, has $L^2(dp)$ norm $t^{-1}\|g-g_t\|_2$. These
bounds are uniform in $u$, and the left-hand side does not depend on the chosen
paths. Averaging over $u$ and
applying~\eqref{eq:smerr} proves~\eqref{eq:scalar}. For the local statement,
multiply $g$ by a smooth cutoff equal to one near all the sampled balls and
extend by zero outside $\Omega$.
\end{proof}

\section{Lifting the first-layer error}\label{sec:lift}
In this section all errors between logarithms are measured in the Euclidean
norm of the Lie algebra. With this convention the first-layer error enters to
the first power, even at high step. A curve has \emph{speed at most $\Lambda$}
if it is horizontal with control bounded by $\Lambda$.

\begin{lemma}[Horizontal paths]\label{lem:path}
Let $\gamma_1,\gamma_2\colon[0,1]\to H$ be horizontal curves from $e$ with
speed at most $\Lambda$. Write $z_i=\log\gamma_i$ and
$b=(z_1)_1-(z_2)_1$ for the first-layer difference. Then, for $0\le s\le1$,
\begin{equation}\label{eq:path}
 |z_1(s)-z_2(s)|\le C_\Lambda\left(|b(s)|+\int_0^s|b(s')|\dd s'\right).
\end{equation}
\end{lemma}

\begin{proof}
All coordinates and their a.e.\ derivatives are bounded in terms of $\Lambda$.
For $j>1$ the horizontal equation, obtained by differentiating the group law in
its second variable, reads $(\dot z_i)_j=P_j((z_i)_{<j})(\dot z_i)_1$ with a
polynomial matrix $P_j$. Put $A_i=P_j((z_i)_{<j})$ and subtract:
\[
 (\dot z_1-\dot z_2)_j=(A_1-A_2)(\dot z_1)_1+A_2\dot b .
\]
The integral of the first term is bounded by a constant times the integral of
the lower-layer errors. For the second,
$\int_0^sA_2\dot b=A_2(s)b(s)-\int_0^s\dot A_2b$, where $A_2$ and $\dot A_2$ are
bounded and $b(0)=0$. Induction on $j$, together with
$\int_0^s\int_0^{s'}|b|\le\int_0^s|b|$ for $s\le1$, gives~\eqref{eq:path}.
\end{proof}

\begin{lemma}[Paths with higher-layer forcing]\label{lem:perturbedpath}
Let $\gamma_1\colon[0,1]\to H$ be absolutely continuous in logarithmic
coordinates, with $\gamma_1(0)=e$ and bounded left-trivialized velocity
$v=\sum_jv_j$, $v_j\in W_j$, and let $\gamma_2$ be a horizontal curve from $e$
with bounded speed. With $b$ as in Lemma~\ref{lem:path},
\begin{equation}\label{eq:perturbedpath}
 |z_1(s)-z_2(s)|\le C\left(|b(s)|+
 \int_0^s |b(s')|\dd s'+\int_0^s\sum_{j\ge2}|v_j(s')|\dd s'\right),
\end{equation}
where $C$ depends only on the bounds for the curves and their velocities and on
$H$.
\end{lemma}

\begin{proof}
Differentiating the BCH product, in grade $j$ the first curve satisfies
\[
 (\dot z_1)_j=P_j((z_1)_{<j})v_1
 +\sum_{a=2}^{j} P_{ja}((z_1)_{<j})v_a ,
\]
with $P_{jj}=\id$ and polynomial coefficients, bounded on the relevant range.
The second curve satisfies the same equation without the sum. Subtracting and
integrating, the additional terms contribute at most
$C\int_0^s\sum_{a\ge2}|v_a|$. The difference of the first-layer derivatives is
$\dot b$, and the integration by parts of Lemma~\ref{lem:path} uses the
coefficient along the second curve, whose derivative is bounded. Induction on
$j$ gives~\eqref{eq:perturbedpath}.
\end{proof}

\begin{proposition}[Quantitative lift]\label{prop:lift}
Fix $M>0$, a Lipschitz bound $\Lambda_0$ and a bound $\Lambda_1$ for affine
coefficients. There are $A>M$, depending only on $M$, the groups and the fixed
coordinate choices, and $C$, depending also on $\Lambda_0$ and $\Lambda_1$, with
the following property. Let $f\colon\Bcc_A\to H$ be $\Lambda_0$-Lipschitz with
$f(e)=e$, let $a\in W_1$ and a linear map $D\colon V_1\to W_1$ satisfy
$|a|+\|D\|\le\Lambda_1$, and put
\[
 e_f(x)=h_H(f(x))-a-Dh_G(x),\qquad
 \epsilon=\frac{1}{|\Bcc_A|}\int_{\Bcc_A} |e_f(x)|\dd x .
\]
Then there are a graded linear map $S\colon\g\to\h$ with $S|_{V_1}=D$,
depending only on $D$ and on fixed Lie algebra choices, and $g_0\in H$ with
$|\log g_0|\le C$, such that $M_S(x)=\exp(S\log x)$ satisfies
\begin{align}
 \int_{\Bcc_M}\big|\log f(y)-\log(g_0 M_S(y))\big|\dd y
 &\le C\epsilon ,\label{eq:fit}\\
 \big\|S\BCH_G(X,Y)-\BCH_H(SX,SY)\big\|_{C^1(\mathcal B)}
 &\le C_{\mathcal B}\epsilon \label{eq:almost}
\end{align}
for each bounded coordinate box $\mathcal B\subset\g\times\g$.
\end{proposition}

\begin{proof}
\emph{Comparison along paths.}\enspace Let $\gamma$ be a horizontal path in $G$
from $e$ with control $\xi$ and speed at most $L_*$, and let $x$ be such that
$x\gamma([0,1])\subset\Bcc_A$. Compare the curve
$s\mapsto f(x)^{-1}f(x\gamma(s))$ with the horizontal curve from $e$ in $H$ with
control $D\xi$. Both have bounded speed and, since $h_H$ is additive, their
first-layer difference is exactly $e_f(x\gamma(s))-e_f(x)$. If $w=\gamma(1)$ and
$z$ is the endpoint of the model curve, Lemma~\ref{lem:path} gives
\begin{equation}\label{eq:increment}
 \big|\log(f(x)^{-1}f(xw))-\log z\big|
 \le C\left(|e_f(x)|+|e_f(xw)|+\int_0^1 |e_f(x\gamma(s))|\dd s\right).
\end{equation}
For $x\in\Bcc_1$ we have $d_{\rm cc}(e,x\gamma(s))\le1+L_*$; we choose
$A>\max(M,1+L_*)$, with $L_*$ fixed below. Integrating~\eqref{eq:increment} over
$x\in\Bcc_1$ and using the right invariance of Haar measure, the right-hand side
integrates to at most $C\epsilon$.

\step{The free lift.} Let $\sstep=\max(\operatorname{step}G,\operatorname{step}H)$
and let $U$ be the simply connected free nilpotent Lie group of step $\sstep$
generated by $V_1$, with Lie algebra $\fu$; equivalently, $\fu$ is the free Lie
algebra on $V_1$ modulo brackets of length greater than $\sstep$, with the BCH
group law. The maps $\id_{V_1}$ and $D$ extend uniquely to graded Lie algebra
homomorphisms $\pi\colon\fu\to\g$ and $A_D\colon\fu\to\h$; $\pi$ is onto, and the
entries of $A_D$ are polynomial in $D$. Let $\Pi\colon U\to G$ and
$\mathcal A_D\colon U\to H$ be the corresponding group homomorphisms. Choose a
graded linear right inverse $\sigma$ of $\pi$; then $\sigma|_{V_1}=\id$. Put
$S=A_D\sigma$ and $\mathfrak j=\ker\pi$, a graded ideal of $\fu$. Then $S$ is
graded and $S|_{V_1}=D$.

\step{The relations.} Fix a homogeneous basis $r_1,\dots,r_m$ of $\mathfrak j$
and, for each $i$, a horizontal path in $U$ from $e$ to $\exp r_i$, parametrized at constant speed on $[0,1]$. Its
projection by $\Pi$ is a closed path in $G$ with the same control. The model
curve in $H$ is the image of the path in $U$ under $\mathcal A_D$, so its
endpoint is $\mathcal A_D(\exp r_i)=\exp(A_Dr_i)$, whereas the actual increment
is $f(x)^{-1}f(x)=e$ for every $x$. Integrating~\eqref{eq:increment} over
$\Bcc_1$ gives
\begin{equation}\label{eq:relations}
 |\Bcc_1|\,|A_D r_i|\le C\epsilon\quad(1\le i\le m),
 \qquad\text{hence}\qquad \|A_D|_{\mathfrak j}\|\le C\epsilon ;
\end{equation}
if $\mathfrak j=0$ there is nothing to prove. Figure~\ref{fig:relations}
illustrates this comparison.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[node distance=12mm and 14mm]
\node[flowbox,text width=32mm] (u) {$U$ (free group)\\$e\leadsto\exp r$};
\node[flowbox,text width=38mm,below left=of u] (g) {$G$\\$e\leadsto e$};
\node[important,text width=40mm,below right=of u] (h) {$H$ (model)\\$e\leadsto\exp(A_Dr)$};
\draw[flowarrow] (u)--node[figlabel,above left]{$\Pi$}(g);
\draw[flowarrow] (u)--node[figlabel,above right]{$\mathcal A_D$}(h);
\draw[flowarrow,dashed,teal] (g)--node[figlabel,below,text width=40mm]{averaged path comparison}(h);
\node[figlabel,above=2mm of u] {$r\in\ker\pi$};
\end{tikzpicture}
\caption{Testing a source relation $r\in\ker\pi$. A horizontal path in $U$ from $e$ to $\exp r$ projects to a closed path in $G$, so the actual increment of $f$ along every translate is the identity, whereas the model increment in $H$ is $\exp(A_Dr)$. Averaging the path error over translates controls $A_Dr$ without assuming that $D$ extends to a homomorphism. The dashed arrow is a comparison, not a homomorphism.}
\label{fig:relations}
\end{figure}

The map
\[
 R_0(X,Y)=\sigma\BCH_G(X,Y)-\BCH_U(\sigma X,\sigma Y)
\]
is a fixed polynomial with values in $\mathfrak j$, because $\pi R_0=0$, and so
are its derivatives. Since $A_D$ is a Lie algebra homomorphism,
$A_D\BCH_U(\sigma X,\sigma Y)=\BCH_H(SX,SY)$, so the defect in~\eqref{eq:almost}
equals $A_DR_0(X,Y)$. Thus~\eqref{eq:relations} proves~\eqref{eq:almost},
including the derivative bound. There is no need to replace $D$ by a nearby
exact homomorphism.

\step{Fitting the values.} For each $w\in\Bcc_{M+1}$ choose a horizontal path in
$U$ from $e$ to $\exp(\sigma\log w)$. These endpoints lie in a fixed compact set,
so the paths can be parametrized on $[0,1]$ with a common speed bound, computed
with the horizontal metric of $U$ induced by $V_1$. Let $L_*$ exceed this bound
and the speeds of the finitely many relation paths; since projection to $G$
preserves controls, this fixes $A$, independently of $D$ and $f$. The projected
path ends at $w$, and the model endpoint is
$\mathcal A_D(\exp\sigma\log w)=M_S(w)$. Applying~\eqref{eq:increment} and
integrating over $\{x\in\Bcc_1:xw\in\Bcc_M\}$ gives
\[
 \int_{\{x\in\Bcc_1:\,xw\in\Bcc_M\}}
 \big|\log(f(x)^{-1}f(xw))-S\log w\big|\dd x\le C\epsilon .
\]
The integrand does not depend on the path, so we may integrate in $w$ without a
measurable selection; the substitution $y=xw$ gives
\[
 \int_{\Bcc_1}\int_{\Bcc_M}
 \big|\log(f(x)^{-1}f(y))-S\log(x^{-1}y)\big|\dd y\dd x
 \le C\epsilon .
\]
Choose $x_0\in\Bcc_1$ for which the inner integral is at most its average, and
put $g_0=f(x_0)M_S(x_0)^{-1}$. On bounded sets the BCH product is Lipschitz in
coordinates, with constants controlled by $f(e)=e$, $\Lambda_0$ and $\Lambda_1$.
Multiplying on the left by $f(x_0)$ therefore gives a fit of $f(y)$ by
\[
 f(x_0)M_S(x_0^{-1}y)=g_0M_S(x_0)M_S(x_0^{-1}y)
\]
with $L^1$ error $C\epsilon$ on $\Bcc_M$.
Finally,~\eqref{eq:almost} applied to $(\log x_0,\log(x_0^{-1}y))$ replaces
$M_S(x_0)M_S(x_0^{-1}y)$ by $M_S(y)$ at an additional cost $C\epsilon$. This
proves~\eqref{eq:fit}.
\end{proof}

\section{Equivariant smoothing and normalized derivatives}\label{sec:smooth}
\subsection{Center of mass}
Fix a nonnegative inversion-symmetric kernel $\va\in\cc(G)$ with $\int\va=1$.
By symmetry its mean logarithm vanishes in every layer. For a compactly
supported probability measure $\nu$ on $H$, let $\barc(\nu)$ be the unique
$\bar y\in H$ with
\[
 \int\log(\bar y^{-1}y)\dd\nu(y)=0 .
\]
In grade $j$ this equation is linear in $(\log\bar y)_j$ with coefficient $-1$,
and its remaining terms involve only lower grades of $\log\bar y$ and $\log y$.
Hence $\bar y$ exists and is unique, and $\log\bar y$ is a polynomial in
finitely many coordinate moments of $\nu$. By the equation and uniqueness, the
center commutes with left translations and with graded homomorphisms, in
particular with dilations:
$\barc((\ell_z)\push\nu)=z\,\barc(\nu)$ and $\barc(L\push\nu)=L(\barc(\nu))$.
This is the compactly supported case of the center of mass
of~\cite[\S3]{KMX}. The center is taken in the target group, not
coordinatewise, and we do not claim that the smoothed maps below satisfy the
contact equations.

\subsection{The smoothing}
Put
\begin{equation}\label{eq:smooth}
 F_t(p)=\barc\big((u\mapsto F(p\delta_t u))\push(\va(u)\dd u)\big).
\end{equation}
All statements are made where the sampling points $p\delta_t\supp\va$ lie in
$\Omega$, which includes any fixed relatively compact region for small $t$.
Because the mean logarithm of $\va$ vanishes, the smoothing fixes every map
$p\mapsto zL(p)$ with $z\in H$ and $L$ a graded homomorphism. The map
$(p,t)\mapsto F_t(p)$ is smooth for $t>0$, since each moment is the integral of
a polynomial in $\log F(y)$ against $t^{-Q}\va(\delta_{1/t}(p^{-1}y))\dd y$.

\step{Moment estimate.} Fix a compact parameter set
$\mathcal X\times[\tau_-,\tau_+]$, with $\mathcal X\subset G$ and
$0<\tau_-<\tau_+$, and a bounded region $\mathcal Y$ containing all
$x\delta_\tau\supp\va$ for $(x,\tau)$ in a neighborhood of it. For maps $f,g$
whose logarithms are bounded on $\mathcal Y$ by a fixed constant,
\begin{equation}\label{eq:moment}
 \|\log f_\tau(x)-\log g_\tau(x)\|_{C^1(\mathcal X\times[\tau_-,\tau_+])}
 \le C\int_{\mathcal Y}|\log f(y)-\log g(y)|\dd y ,
\end{equation}
where $C$ depends on the parameter set, $\mathcal Y$, $\va$ and the logarithmic
bound, but not on $f$ and $g$. Indeed, the derivatives in $(x,\tau)$ fall on the
kernel, and the moment polynomials and the polynomial giving the center have
bounded first and second derivatives on the relevant bounded ranges; no
derivatives of $f$ or $g$ are needed. Similarly, if two families of integrands
depend smoothly on parameters, with bounded $C^1$ norms and $C^1$ distance at
most $\eta$ uniformly in $u\in\supp\va$, then their centers differ by $O(\eta)$
in $C^1$, by differentiating the moment polynomials.

\subsection{Normalized derivatives}
For $z\in H$ let $\theta_z=d(\ell_{z^{-1}})_z\colon T_zH\to\h$ denote left
trivialization. For a left-invariant vector field $Z$ on $G$ of weight $w$, that
is $Z\in V_w$, put
\begin{equation}\label{eq:normal}
 \Bt(Z)=t^w\delta_{1/t}\theta_{F_t}dF_t(Z),\qquad
 \Ut=t\,\delta_{1/t}\theta_{F_t}\partial_t F_t ,
\end{equation}
and extend $\Bt$ linearly to $\g$; here $\delta_{1/t}$ acts on $\h$. We write
$\off\Bt$ for the sum of the blocks $V_i\to W_j$ of $\Bt$ with $i\ne j$. By
equivariance and~\eqref{eq:blow},
\begin{equation}\label{eq:rescale}
 (F^{p,r})_\tau(x)
 =\delta_{1/r}\big(F(p)^{-1}F_{r\tau}(p\delta_r x)\big).
\end{equation}
For $r=t$, the quantities~\eqref{eq:normal} at $p$ are exactly the
left-trivialized derivatives of~\eqref{eq:rescale} at $(x,\tau)=(e,1)$, in the
directions $Z$ and $\partial_\tau$. The blow-ups have uniformly bounded
logarithms on every fixed sampling region, by the Lipschitz bound. Hence
$d_H(F_t(p),F(p))\le Ct$ and $|\Bt|+|\Ut|\le C$ locally uniformly.

\begin{proposition}\label{prop:square}
There is $A>0$ such that, for $t$ small and $p$ in a fixed relatively compact
subset of $\Omega$,
\begin{equation}\label{eq:key}
 |\Ut(p)|+|\off\Bt(p)|\le C\beta_A(h_H\circ F;p,t).
\end{equation}
Consequently, for $K_0\Subset\Omega$ and sufficiently small $t_0$,
\begin{equation}\label{eq:square}
 \int_0^{t_0}\!\int_{K_0}
 \big(|\Ut|^2+|\off\Bt|^2\big)\dd p\,\frac{dt}{t}<\infty .
\end{equation}
\end{proposition}

\begin{proof}
Choose $M$ so large that $\Bcc_M$ contains the sampling region $\mathcal Y$ for
the smoothing near $(x,\tau)=(e,1)$, and let $A$ be given by
Proposition~\ref{prop:lift}. Apply that proposition to $f=F^{p,t}$, which
satisfies $f(e)=e$ and the Lipschitz bound. Since first-layer increments are
additive, $h_H\circ f(u)=\big(h_H F(p\delta_tu)-h_HF(p)\big)/t$, so the
horizontal least-squares fit of $h_H\circ f$ on $\Bcc_A$ is exactly the
minimization in~\eqref{eq:beta} for $h_H\circ F$. The Gram matrix of $1$ and the
horizontal coordinates on $\Bcc_A$ is fixed and positive definite, so the
optimal coefficients are bounded, and by the Cauchy--Schwarz inequality the
$L^1$ average error satisfies $\epsilon\le\beta:=\beta_A(h_H\circ F;p,t)$.
By~\eqref{eq:fit} and~\eqref{eq:moment}, replacing $f$ by $g_0M_S$ in the
smoothing costs $C\beta$ in the $C^1$ norm of the logarithms near $(e,1)$.

For the model map, compare $g_0M_S(x\delta_\tau u)$ with
$g_0M_S(x)M_S(\delta_\tau u)$. By~\eqref{eq:almost} and the chain rule on
bounded boxes, their logarithms differ by $O(\beta)$ in $C^1(x,\tau)$, uniformly
for $u\in\supp\va$. The second family has center exactly $g_0M_S(x)$, because
$\int S\delta_\tau\log u\,\va(u)\dd u=0$. The parametrized moment estimate
therefore gives
\[
 \|\log f_\tau(x)-\log(g_0 M_S(x))\|_{C^1(x,\tau)}\le C\beta
\]
near $(e,1)$. At $(e,1)$ the map $(x,\tau)\mapsto g_0M_S(x)$ has
left-trivialized derivatives $S$ in $x$ and $0$ in $\tau$, whereas those of
$f_\tau(x)$ are $\Bt(p)$ and $\Ut(p)$. Since left trivialization is smooth on
bounded ranges, $|\Bt(p)-S|+|\Ut(p)|\le C\beta$. As $S$ preserves grades,
$\off\Bt(p)=\off(\Bt(p)-S)$, which proves~\eqref{eq:key}.
Lemma~\ref{lem:scalar} applied to $g=h_H\circ F$ gives~\eqref{eq:square}.
\end{proof}

\section{Localization at a graded minor}\label{sec:local}
By Proposition~\ref{prop:upper}, both sides of~\eqref{eq:main} vanish on the
exceptional null set and on the set of points where $L_p$ is not onto. We cover
the remaining set, up to a null set, by countably many compact sets
$E\Subset\Omega$ with the following properties.
\begin{enumerate}
\item[(E1)] The map $c\mapsto T_c$ is continuous on $E$, and $F^{c,r}\to L_c$ as
$r\downarrow0$, uniformly for $c\in E$ and arguments in any fixed bounded set.
\item[(E2)] There is a fixed graded subspace $P=\bigoplus_jP_j$ of $\g$ with
$P_j\subset V_j$ and $\dim P_j=\dim W_j$, and an orthonormal basis
$E_1,\dots,E_n$ of $P$ adapted to the grading, ordered and oriented so that
\begin{equation}\label{eq:minor}
 \Delta(c)=\det(T_c|_P)\ge d_0>0\qquad(c\in E).
\end{equation}
\end{enumerate}
We also regard $E_1,\dots,E_n$ as left-invariant vector fields and write $w_i$
for the weight of $E_i$, so that $\sum_iw_i=\sum_jj\dim W_j=R$.

Such a cover exists. Exhaust $\Omega$ by compact sets and use Lusin's and
Egorov's theorems. For the uniformity in (E1), consider the supremum of
$d_H(F^{c,r}(u),L_c(u))$ over $u$ in the closed unit ball and rational
$r<1/k$; by continuity it is a supremum over a countable dense set, hence
measurable in $c$, and it tends to zero almost everywhere as $k\to\infty$. The
homogeneity relation $F^{c,r}(\delta_\lambda u)=\delta_\lambda F^{c,\lambda r}(u)$
then gives uniformity on every fixed larger ball. Since $T_c$ maps each $V_j$
onto $W_j$, each diagonal block has a nonzero coordinate minor; refining
according to these minors, their signs and closed positive lower bounds gives
(E2). We fix one nonempty such $E$.

\subsection{The projection factor}
Let $\pi_P(x)=\pr_{P^\perp}(\log x)$. For a graded linear map $T$ transverse to
$P$, that is, with $T|_P$ invertible, put
\begin{equation}\label{eq:projection}
 j_P(T)=\big|\det(\pr_{P^\perp}|_{\ker T})\big|
 =\frac{|\det(T|_P)|}{J_n(T)} .
\end{equation}
Indeed, the square map $X\mapsto(TX,\pr_{P^\perp}X)$ has determinant of absolute
value $|\det(T|_P)|$ in the decomposition $\g=P\oplus P^\perp$, and
$J_n(T)\,j_P(T)$ in the decomposition $\g=(\ker T)^\perp\oplus\ker T$. In
particular, for a graded epimorphism $L$ with $dL_e=T$,
\begin{equation}\label{eq:projcost}
 \Leb^{N-n}(\pi_P(C))=j_P(T)\,\lambda_{\ker L}(C)
 \qquad(C\subset\ker L\text{ compact}),
\end{equation}
where zero-dimensional Lebesgue measure gives mass one to the zero space. Define
the positive continuous function $c_P$ on $E$ and its maximum,
\begin{equation}\label{eq:c}
 c_P(x)=j_P(T_x)\,\imk(\ker L_x),\qquad C_E=\max_{x\in E}c_P(x).
\end{equation}
\begin{proposition}[Local reverse coarea inequality]\label{prop:localreverse}
Let $Q\ge R$, let $\Omega\subset G$ be open, let $E\Subset\Omega$ be a nonempty
compact set, and let $F\colon\Omega\to H$ be continuous, with $F|_E$ Lipschitz.
Assume that (E1) and (E2) hold for $F$ on $E$; in particular $F$ has full
ambient blow-ups at every point of $E$. Let $F_t$ be the center-of-mass
smoothing~\eqref{eq:smooth}, and assume that for some $t_0>0$
\begin{equation}\label{eq:tubesquare}
 \int_0^{t_0}\!\int_{\{\dist_d(p,E)\le8t\}}
 \big(|\Ut(p)|^2+|\off\Bt(p)|^2\big)\dd p\,\frac{dt}{t}<\infty.
\end{equation}
Then for every Borel set $B\subset E$ the function
$a\mapsto\M_d^q(B\cap F^{-1}(a))$ is measurable for the completed Haar measure,
and, writing $\mu_F(B)$ for its integral,
\begin{equation}\label{eq:objective}
 \int_B \Delta(p)\dd p\le C_E\,\mu_F(B)
 =C_E\int_H\M_d^q(B\cap F^{-1}(a))\dd a ,
\end{equation}
where $\Delta$ and $C_E$ are defined in~\eqref{eq:minor} and~\eqref{eq:c}.
\end{proposition}

The proof occupies the rest of this section and
Sections~\ref{sec:transport}--\ref{sec:finish}. For the open-domain theorem,
hypothesis~\eqref{eq:tubesquare} follows from Proposition~\ref{prop:square}.
Since $F$ is only assumed continuous, the uniform bounds for the normalized
derivatives near $E$ come from the ambient blow-ups, as the next lemma shows.
Measurability needs only the Lipschitz bound on $E$: the compact-content and
null-set arguments of Proposition~\ref{prop:upper} use only values on $E$.
Finally, $\Delta(p)/c_P(p)=\Co(L_p)$ by~\eqref{eq:projection}, so the
inequality~\eqref{eq:objective} is sharp up to the oscillation of $c_P$ on $E$;
this oscillation is removed in Section~\ref{sec:assembly}.

\begin{lemma}[Uniformity in shrinking neighborhoods]\label{lem:tube}
Fix $A_0<\infty$ and a compact interval $I_0\subset(0,\infty)$. For $p$ with
$\dist_d(p,E)\le A_0r$ let $c\in E$ be a nearest point. Then, as
$r\downarrow0$, uniformly in such $p$ and on each fixed compact coordinate box,
\begin{equation}\label{eq:tube}
 \log (F^{p,r})_\tau(x)=T_c\log x+o(1)
 \quad\text{in Euclidean }C^1(x,\tau),\ \tau\in I_0 .
\end{equation}
In particular $\Bt(p)=T_c+o(1)$ and $\Ut(p)=o(1)$ as $t\downarrow0$, uniformly
for $\dist_d(p,E)\le A_0t$.
\end{lemma}

\begin{proof}
Write $p=c\delta_rv$ with $d(e,v)\le A_0$. Then
$F^{p,r}(u)=F^{c,r}(v)^{-1}F^{c,r}(vu)$, which by (E1) is uniformly close in
coordinates to $L_c(v)^{-1}L_c(vu)=L_c(u)$ on every fixed larger box. Since
$L_c$ is fixed by the smoothing,~\eqref{eq:moment} at the scales $\tau\in I_0$
gives~\eqref{eq:tube}. For the last statement take $r=t$ and $(x,\tau)=(e,1)$
in~\eqref{eq:rescale}. All sampling points lie in $\Omega$ for small $r$, since
$E$ has positive distance from $G\setminus\Omega$ when $\Omega\ne G$.
\end{proof}

\subsection{Smooth cutoffs with integrable derivatives}\label{sec:cutoffs}
Put $\rho(y)=\dist_d(y,E)$ and choose a nonnegative $\psi\in\cc(G)$ with
$\int\psi=1$ and $\supp\psi\subset B_d(e,1/4)$. Let
$\Theta\colon[0,\infty)\to[0,1]$ be smooth, equal to one on $[0,2]$ and to
zero on $[3,\infty)$, and set
\begin{equation}\label{eq:cut}
 \chi_t(p)=\int\Theta\big(\rho(y)/t\big)\,t^{-Q}\psi\big(\delta_{1/t}(p^{-1}y)\big)\dd y .
\end{equation}
Define $\zeta_t$ in the same way, with the thresholds $5,6$ in place of $2,3$.
Only points $y$ with $d(p,y)<t/4$ contribute, so $\chi_t=1$ on
$\{\rho\le t\}$, $\chi_t=0$ on $\{\rho\ge4t\}$, $\zeta_t=1$ on a neighborhood of
$\supp\chi_t$, and $\supp\zeta_t\subset\{\rho\le7t\}$. Both functions are smooth
in $(p,t)$ for $t>0$, and no spatial derivative falls on $\rho$. A derivative of
the kernel along a left-invariant field of weight $w$ costs $t^{-w}$ in $L^1$,
and a time derivative of the kernel or of $\Theta(\rho/t)$ costs $C/t$. Since
the derivatives vanish where $\chi_t$ is locally constant,
\begin{equation}\label{eq:cutder}
 |\partial_t\chi_t|+\sum_i t^{w_i-1}|E_i\chi_t|
 \le C t^{-1}\ind_{\{t\le\rho\le4t\}} .
\end{equation}
The right-hand side is integrable near $t=0$, since
\begin{equation}\label{eq:annuli}
 \int_0^\delta\!\int_G\ind_{\{t\le\rho(p)\le4t\}}\dd p\,\frac{dt}{t}
 \le(\log4)\,|\{0<\rho\le4\delta\}|\longrightarrow0
 \qquad(\delta\downarrow0).
\end{equation}
We take $t_0$ so small that these neighborhoods and their sampling regions lie
in a fixed relatively compact subset of $\Omega$ for $t\le t_0$, and that the
conclusions of Lemma~\ref{lem:tube} with $A_0=8$ hold with errors small enough
for the estimates below; $t_0$ may be decreased further.

\section{Transport with fixed target labels}\label{sec:transport}
Let $\omega$ be the left-invariant volume form on $H$ which at $e$ is the
Euclidean volume form of the oriented space $\h$; its measure is $da$. Define
the forms
\[
 \alpha_t=F_t^*\omega,\qquad
 \beta_t(Z_1,\ldots,Z_{n-1})=
 \omega_{F_t}(\partial_t F_t,dF_t Z_1,\ldots,dF_t Z_{n-1}),
\]
and the function $J_t=\alpha_t(E_1,\ldots,E_n)$. The form $\beta_t$ should not be
confused with the numbers $\beta_A$ of~\eqref{eq:beta}. Put
$B_t^0=\theta_{F_t}dF_t|_P\colon P\to\h$, computed in the left-invariant frame.
Since $\sum_iw_i=R$ and $\det(\delta_{1/t}|_\h)=t^{-R}$,
\begin{equation}\label{eq:det}
 J_t=\det B_t^0=\det(\Bt|_P).
\end{equation}
By~\eqref{eq:minor} and Lemma~\ref{lem:tube}, on $\{\rho\le8t\}$ this
determinant is bounded and at least $d_0/2$, and $(\Bt|_P)^{-1}$ is bounded. On
this set define $V_t=\sum_iv_iE_i$ by
\begin{equation}\label{eq:v}
 v=-\zeta_t(B_t^0)^{-1}\theta_{F_t}\partial_tF_t,\qquad\text{equivalently}\qquad
 v_i=-\zeta_t t^{w_i-1}\big[(\Bt|_P)^{-1}\Ut\big]_i ,
\end{equation}
and extend $V_t$ by zero to $G$. This is a smooth time-dependent vector field
for $t>0$, with supports in a common compact set. On a neighborhood of
$\supp\chi_t$, where $\zeta_t=1$, it keeps the smoothed labels fixed:
\begin{equation}\label{eq:label}
 \partial_t F_t+dF_t(V_t)=0.
\end{equation}
Moreover, by Lemma~\ref{lem:tube},
\begin{equation}\label{eq:speed}
 |v_i(t,p)|\le t^{w_i-1}\sigma(t)\quad(p\in G),\qquad
 \sigma(t)\downarrow0\quad(t\downarrow0),
\end{equation}
where $\sigma(t)=\sup_{0<s\le t}\sup_{\rho(p)\le8s}\zeta_s(p)\,
\big|(\mathsf B_s|_P)^{-1}\mathsf U_s(p)\big|$ is nondecreasing. The field may have
components along basis vectors of $P$ of every weight, not only in the first
layer.

\begin{lemma}[The determinant defect]\label{lem:defect}
On a neighborhood of $\supp\chi_t$,
\begin{align}
 \partial_t J_t+\diver(J_tV_t)
 &=\sum_{i<j}(-1)^{i+j}
 \beta_t\big([E_i,E_j],E_1,\ldots,\widehat E_i,\ldots,
                    \widehat E_j,\ldots,E_n\big)
 =: \Gamma_t,\label{eq:bracket}\\
 |\Gamma_t|&\le C t^{-1}|\Ut|\,|\off\Bt| .\label{eq:quadratic}
\end{align}
\end{lemma}

\begin{proof}
\emph{The identity.}\enspace The pullback of $\omega$ by $(t,p)\mapsto F_t(p)$
is $\alpha_t+dt\wedge\beta_t$. Since $\omega$ is closed, taking the exterior
derivative gives $\partial_t\alpha_t=d_G\beta_t$, where $d_G$ denotes the
exterior derivative in $p$. By~\eqref{eq:label}, $\beta_t=-\iota_{V_t}\alpha_t$,
so that
\[
 \beta_t(E_1,\ldots,\widehat E_i,\ldots,E_n)=(-1)^iv_iJ_t .
\]
Evaluate $d_G\beta_t$ on $E_1,\dots,E_n$ by the invariant formula for the
exterior derivative. The derivative terms sum to
$-\sum_iE_i(v_iJ_t)=-\diver(J_tV_t)$, because left-invariant fields are
divergence free, and the bracket terms are exactly~\eqref{eq:bracket}. This use
of the closed volume form accounts for the group law of the target without
differentiating a moving frame.

\step{The cancellation.} Consider a nonzero summand, and let $k=w_i+w_j$, so
that $[E_i,E_j]\in V_k$. Write $Z_1,\dots,Z_{n-1}$ for the bracket and the
remaining vectors $E_l$ in the indicated order, with weights
$a_1,\dots,a_{n-1}$; then $\sum_la_l=R$. By~\eqref{eq:normal},
\[
 \det(\Ut,\Bt Z_1,\ldots,\Bt Z_{n-1})
 =t^{1+\sum_l a_l}\det(\delta_{1/t}|_{\h})\,
   \beta_t(Z_1,\ldots,Z_{n-1})
 =t\,\beta_t(Z_1,\ldots,Z_{n-1}).
\]
Now replace each spatial column $\Bt Z_l$ by its grade-preserving part. Since
$k>w_i,w_j$, none of the $\dim W_k$ basis vectors of $P_k$ was deleted, and the
bracket contributes one more vector of weight $k$. Thus $\dim W_k+1$ of the
modified columns lie in $W_k$, and the modified determinant vanishes for every
time column. This also holds when $W_k=0$, and it does not require
$[E_i,E_j]\in P$. Subtracting the vanishing determinant one column at a time and
using the uniform bounds for $\Bt$, we get
$|\det(\Ut,\Bt Z_1,\dots,\Bt Z_{n-1})|\le C|\Ut|\,|\off\Bt|$,
hence~\eqref{eq:quadratic}. For $n=1$ the sum in~\eqref{eq:bracket} is empty. See Figure~\ref{fig:columns}.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[figlabel,text width=40mm] at (1.85,1.85) {Selected spatial columns\\ of weight $k$};
\foreach \x in {0.4,1.3,2.2} {\draw[fill=ink!9,draw=ink!65,rounded corners=1pt] (\x,0.2) rectangle ++(.63,1.1);}
\node[figlabel] at (1.85,-.13) {$d_k=\dim W_k$ columns};
\draw[flowarrow] (3.45,.75)--(5.05,.75) node[midway,above,figlabel] {add bracket};
\node[figlabel,text width=40mm] at (7.25,1.85) {Matching-grade parts\\ after inserting the bracket};
\foreach \x in {5.4,6.4,7.4} {\draw[fill=ink!9,draw=ink!65,rounded corners=1pt] (\x,.2) rectangle ++(.63,1.1);}
\draw[fill=teal!25,draw=teal!85,rounded corners=1pt] (8.4,.2) rectangle ++(.63,1.1);
\node[figlabel] at (8.72,.75) {$[\, ,\,]$};
\node[figlabel] at (7.25,-.13) {$d_k+1$ columns in $W_k$};
\node[figlabel,text=teal] at (7.25,-.65) {linearly dependent};
\end{tikzpicture}
\caption{The graded column-counting cancellation (illustrated for $d_k=3$). The bracket has weight $k=w_i+w_j$, so neither deleted column is of weight $k$. The matching-grade determinant is zero, irrespective of the time column; a nonzero term must include an off-grade factor.}
\label{fig:columns}
\end{figure}

Fix a relatively compact open neighborhood $\mathcal U$ of $E$ in $\Omega$
containing the supports of $\chi_t$ and $\zeta_t$ for $t\le t_0$, and a slightly
larger one on which the smoothings are defined; shrink $t_0$ if necessary. Let
\[
 m_t=\chi_tJ_t\dd p,\qquad m_0=\ind_E\Delta\dd p ,
\]
with densities extended by zero; the extension is smooth for $t>0$, because
$\chi_t$ vanishes near $\partial\mathcal U$. The same convention applies to $R_t$
below, and no extension of $F$ itself is needed. These are positive finite
measures, and by~\eqref{eq:bracket},
\begin{align}
 \partial_t(\chi_tJ_t)+\diver(\chi_tJ_tV_t)
 &=R_t:=\chi_t\Gamma_t+J_t(\partial_t\chi_t+V_t\chi_t),\label{eq:residual}\\
 \int_0^{t_0}\|R_t\|_{L^1}\dd t&<\infty,\qquad
 \|m_t-m_0\|_{\rm TV}\longrightarrow0\quad(t\downarrow0).\label{eq:finite}
\end{align}
For the first term of $R_t$ use~\eqref{eq:quadratic}, the Cauchy--Schwarz
inequality in $dp\,dt/t$ and the tube hypothesis~\eqref{eq:tubesquare}; for the cutoff terms
use~\eqref{eq:speed},~\eqref{eq:cutder} and~\eqref{eq:annuli}. The convergence
of the densities follows by bounded convergence: on $E$ we have $\chi_t=1$ and
$J_t\to\Delta$ by Lemma~\ref{lem:tube}, and outside $E$ the cutoff eventually
vanishes.

\begin{lemma}[Endpoint maps]\label{lem:end}
For $0<s\le t\le t_0$ let $\Phi_{s,t}$ be the flow of $V$ from time $t$ to time
$s$. There are continuous maps $\Phi_{0,t}\colon G\to G$, jointly Borel in
$(t,p)$, such that
\begin{equation}\label{eq:endpoint}
 \Phi_{s,t}\longrightarrow \Phi_{0,t}\text{ uniformly as }s\downarrow0,
 \qquad \sup_{p\in G}d(\Phi_{0,t}(p),p)=o(t)\quad(t\downarrow0).
\end{equation}
\end{lemma}

\begin{proof}
On every compact interval of positive times the flow exists globally, because
the field has compact support. For $0<\tau\le1$ consider
$x(\tau)=\delta_{1/t}(p^{-1}\Phi_{t\tau,t}(p))$, so that $x(1)=e$. In the
left-invariant frame the rescaled velocity has coefficients
$t^{1-w_i}v_i(t\tau,\Phi_{t\tau,t}(p))$, which by~\eqref{eq:speed} are bounded
by $\tau^{w_i-1}\sigma(t\tau)\le\sigma(t)$. On a fixed coordinate ball about $e$
the frame is bounded, so for small $t$ a first-exit argument keeps $x(\tau)$ in
that ball with $|\log x(\tau)|\le C\sigma(t)$ for all $\tau$. The coordinate
speed obeys the same bound, so $x(\tau)$ converges as $\tau\downarrow0$,
uniformly in $p$. Equivalence with a homogeneous gauge gives
$d(p,\Phi_{0,t}(p))\le Ct\,\sigma(t)^{1/\operatorname{step}G}$ when
$\sigma(t)\le1$. Uniform continuity of $d$ on the fixed coordinate ball, left
invariance and dilation give uniform convergence in $d$. Borel measurability
follows by taking $s=t/k$, and continuity in $p$ from the uniform convergence.
\end{proof}

\subsection{One common measure on the graph}\label{sec:graph}
The flow may leave the shrinking neighborhood, so~\eqref{eq:label} alone does
not give $F(\Phi_{0,t}(p))=F_t(p)$ for $p\in\supp\chi_t$. To keep track of the
labels we work in $G\times H$. For $0\le s\le t$ write
$\overline\Phi_{s,t}(p,a)=(\Phi_{s,t}(p),a)$, and put
\[
 M_t=(\id,F_t)\push m_t,\qquad M_0=(\id,F)\push m_0,\qquad
 \mathcal R_t=(\id,F_t)\push(R_t\dd p).
\]
These pushforwards involve only the compact supports of the densities, inside
the neighborhood where the smoothings are defined, and the labels range over a
fixed compact subset of $H$, by continuity and local uniform convergence of the
smoothings. For $\Psi\in\cc(G\times H)$, differentiating
$\int\Psi(p,F_t(p))\dd m_t(p)$ and integrating by parts in~\eqref{eq:residual}
gives
\begin{equation}\label{eq:graph}
 \frac{d}{dt}\int \Psi\dd M_t=\int V_t^p \Psi\dd M_t+\int \Psi\dd\mathcal R_t ,
\end{equation}
where $V_t^p$ differentiates in the first variable at a fixed label. Indeed, the
remaining term is the integral against $m_t$ of
$d_a\Psi(p,F_t(p))[\partial_tF_t+dF_t(V_t)]$, which vanishes
by~\eqref{eq:label}.

\begin{proposition}\label{prop:common}
For $0<\delta\le t_0$ there is a positive finite measure $N_\delta$ on
$G\times H$, concentrated on the graph of $F|_E$, such that
\begin{align}
 N_\delta\le M_0,\qquad
 N_\delta&\le(\overline\Phi_{0,t})\push M_t\quad(0<t\le\delta),\label{eq:dom}\\
 (M_0-N_\delta)(G\times H)&\le
 \int_0^\delta\|R_t\|_{L^1}\dd t\longrightarrow0\quad(\delta\downarrow0).\label{eq:loss}
\end{align}
\end{proposition}

\begin{proof}
\emph{Duhamel formula.}\enspace For $0<s<t$ apply~\eqref{eq:graph} on $[s,t]$ to
the time-dependent test function $\Psi\circ\overline\Phi_{s,\tau}$, which is
smooth with supports in a common compact set, because the velocity has common
compact support. Since
$\partial_\tau(\Psi\circ\overline\Phi_{s,\tau})=-V^p_\tau(\Psi\circ\overline\Phi_{s,\tau})$,
the transport terms cancel and
\[
 (\overline\Phi_{s,t})\push M_t-M_s
 =\int_s^t(\overline\Phi_{s,\tau})\push\mathcal R_\tau\dd\tau
\]
as finite measures, which are determined by smooth test functions. As
$s\downarrow0$, $M_s\to M_0$ weakly by~\eqref{eq:finite} and the uniform
convergence $F_s\to F$ on the relevant compact set. By Lemma~\ref{lem:end} and
dominated convergence with the bound $\|R_\tau\|_{L^1}$,
\begin{equation}\label{eq:duhamel}
 (\overline\Phi_{0,t})\push M_t-M_0
 =\int_0^t(\overline\Phi_{0,\tau})\push\mathcal R_\tau\dd\tau .
\end{equation}
The right-hand side is the pushforward of $R_\tau(p)\dd p\dd\tau$ under
$(\tau,p)\mapsto(\Phi_{0,\tau}(p),F_\tau(p))$ on $(0,t)\times G$, so it is a
countably additive signed measure.

\step{The common measure.} Let
\[
 e_\delta=\int_0^\delta(\overline\Phi_{0,\tau})\push
        (\id,F_\tau)\push(|R_\tau|\dd p)\dd\tau,\qquad
 N_\delta=(M_0-e_\delta)^+ .
\]
For $t\le\delta$,~\eqref{eq:duhamel} shows that the positive measure
$(\overline\Phi_{0,t})\push M_t$ dominates $M_0-e_\delta$. A positive measure that
dominates a signed measure dominates its positive part, as one sees by taking the
supremum over measurable subsets; this proves~\eqref{eq:dom}. The same argument
with $M_0$ gives $N_\delta\le M_0$, so $N_\delta$ is concentrated on the graph of
$F|_E$. Finally $M_0-N_\delta=e_\delta-(M_0-e_\delta)^-\le e_\delta$, whose mass is
$\int_0^\delta\|R_\tau\|_{L^1}\dd\tau$; see Figure~\ref{fig:common}.
\end{proof}

\paragraph{Transport stability.} The signed identity~\eqref{eq:duhamel} also gives, for $0<t\le t_0$,
\[
 \|(\overline\Phi_{0,t})\push M_t-M_0\|_{\rm TV}
 \le\int_0^t\|R_s\|_{L^1}\dd s.
\]
This is an estimate for graph measures, not for individual fibers.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[node distance=7mm and 9mm]
\node[flowbox,text width=28mm] (m1) {$M_{t_1}$};
\node[flowbox,text width=28mm,right=of m1] (m2) {$M_{t_2}$};
\node[flowbox,text width=28mm,right=of m2] (m3) {$M_{t_3}$};
\node[flowbox,text width=28mm,below=of m1] (p1) {$(\overline\Phi_{0,t_1})_\#M_{t_1}$};
\node[flowbox,text width=28mm,below=of m2] (p2) {$(\overline\Phi_{0,t_2})_\#M_{t_2}$};
\node[flowbox,text width=28mm,below=of m3] (p3) {$(\overline\Phi_{0,t_3})_\#M_{t_3}$};
\foreach \i in {1,2,3} {\draw[flowarrow] (m\i)--(p\i);}
\node[important,text width=48mm,below=14mm of p2] (n) {$N_\delta=(M_0-e_\delta)^+$};
\foreach \i in {1,2,3} {\draw[flowarrow,teal,dashed] (n.north) -- (p\i.south);}
\node[flowbox,text width=30mm,below=8mm of n] (m0) {$M_0$ (actual graph)};
\draw[flowarrow,teal,dashed] (n)--(m0);
\node[figlabel,anchor=west,text width=32mm,align=left] at ([xshift=4mm]n.east) {dashed arrow $\mu\dashrightarrow\lambda$:\\ $\mu\le\lambda$ (domination)};
\end{tikzpicture}
\caption{One retained measure on the actual graph. Solid arrows are pushforwards by $\overline\Phi_{0,t_i}$, which move only the source coordinate and leave the target label unchanged. Dashed arrows denote domination, not pushforward. All times $0<t_i\le\delta$ share the same $N_\delta$, and the lost mass $M_0-N_\delta$ is bounded by the integrated residual.}
\label{fig:common}
\end{figure}

\section{A sharp bound for one cover member}\label{sec:sharp}
For $0<t\le t_0$ the map $F_t$ is a smooth submersion near $\supp\chi_t$, since
$J_t>0$ there. Hence there are finite measures $\kappa_{t,a}$, $a\in H$,
supported on $\supp\chi_t\cap F_t^{-1}(a)$, with
\begin{equation}\label{eq:kappa}
 \int \Psi\dd M_t=\int_H\int_G \Psi(x,a)\dd\kappa_{t,a}(x)\dd a
\end{equation}
for every nonnegative Borel function $\Psi$ on $G\times H$. We use the version
defined by smooth changes of variables for \emph{every} label $a$. Cover
$\supp\chi_t$ by finitely many submersion charts $x\mapsto(\log F_t(x),v(x))$,
and choose compactly supported partition functions summing to one near
$\supp\chi_t$. In each chart multiply $\chi_tJ_t$ by the partition function and
by the absolute value of the Jacobian of the inverse chart, and integrate in $v$
over the slice $\{\log F_t=\log a\}$. These measures are finite and measurable in
$a$. On overlaps, two charts differ by a transition
$(y,v)\mapsto(y,\widetilde v(y,v))$, whose Jacobian is that of
$v\mapsto\widetilde v(y,v)$. By the ordinary change of variables at fixed $y$,
any other submersion chart may therefore be used on the portion considered, with
no chart-dependent exceptional labels. If $\log F_t$ is replaced by another
smooth target coordinate, the target volume has to be changed accordingly.

\begin{lemma}\label{lem:cover}
For each $\eps>0$ there is $r_*>0$ such that
\begin{equation}\label{eq:cover}
 \big((\Phi_{0,t})\push\kappa_{t,a}\big)(D_*)\le(C_E+\eps)\,r^q
\end{equation}
for all $0<r<r_*$, $r/2\le t\le r$, $a\in H$ and every compact set
$D_*\subset G$ of diameter $r$; in the spherical case, for every closed ball
$D_*$ of diameter $r$.
\end{lemma}

\begin{proof}
Let $C'=\supp\chi_t\cap F_t^{-1}(a)\cap\Phi_{0,t}^{-1}(D_*)$, a compact set; the
left-hand side of~\eqref{eq:cover} equals $\kappa_{t,a}(C')$. Assume that $C'$ is
nonempty, choose $p\in C'$ and a nearest point $c\in E$, so that
$d(p,c)\le4t$, and put
\[
 C=\delta_{1/r}(p^{-1}C'),\qquad D'=\delta_{1/r}(p^{-1}D_*).
\]
By~\eqref{eq:endpoint}, every point of $C'$ lies within $o(r)$ of $D_*$. Hence
$C$ contains $e$ and lies in the $o(1)$-neighborhood of $D'$, uniformly in all
choices; in particular $\diam C\le1+o(1)$ and $C$ lies in a fixed ball. In the
spherical case $D'$ is a closed ball of radius $1/2$ with bounded center. Fix a
large open product box $\mathcal B\subset P\oplus P^\perp$ that contains all such
sets $\log C$ at positive distance from its boundary.

\step{A single chart for the preimage.} For $X=u+v\in\mathcal B$ with $u\in P$
and $v\in P^\perp$ put
\[
 G_{p,r,t}(X)=\log\delta_{1/r}
       \big(F_t(p)^{-1}F_t(p\delta_r\exp X)\big).
\]
By Lemma~\ref{lem:tube} and~\eqref{eq:rescale} with $\tau=t/r\in[1/2,1]$,
followed by centering at the smoothed value at $e$,
\begin{equation}\label{eq:chart}
 G_{p,r,t}(X)=T_c X+o(1)\quad\text{in }C^1(\overline{\mathcal B})
\end{equation}
uniformly. The smallest singular value of $T_c|_P$ is bounded below uniformly.
Integrating along segments in $u$ at fixed $v$ shows that
$|G_{p,r,t}(u_1+v)-G_{p,r,t}(u_2+v)-T_c(u_1-u_2)|\le o(1)|u_1-u_2|$. Hence
$X\mapsto(G_{p,r,t}(X),v)$ is an injective smooth chart on $\mathcal B$ with
invertible derivative. Every point of $\log C$ lies on the slice
$\{G_{p,r,t}=0\}$, because $F_t=a$ on $C'$ and $p\in C'$. For $v\in\pi_P(C)$ let
$X(v)$ be the unique point of the slice with $\pr_{P^\perp}X(v)=v$.

\step{The two determinants.} In the coordinate $X$ the source Haar measure is
$r^Q\dd X$, and in the normalized target coordinate $y=G_{p,r,t}(X)$ the target
Haar measure is $r^R\dd y$, since left translations preserve Haar measure. The
chart rule for~\eqref{eq:kappa} gives, with $p_v=p\delta_r\exp X(v)$,
\begin{equation}\label{eq:chartmass}
 \kappa_{t,a}(C')=r^{q}\int_{\pi_P(C)}
 \frac{\chi_t(p_v)J_t(p_v)}
      {|\det D_uG_{p,r,t}(X(v))|}\dd v .
\end{equation}
Let $\widetilde F(x)=\delta_{1/r}\big(F_t(p)^{-1}F_t(p\delta_r x)\big)$.
Evaluating $\widetilde F^*\omega$ on $E_1,\dots,E_n$ at $x$ gives exactly
$J_t(p\delta_rx)$, because $r^{\sum_iw_i}r^{-R}=1$. By~\eqref{eq:chart} this
evaluation is $\Delta(c)+o(1)$ on the box, since it equals $\Delta(c)$ for $L_c$.
The denominator in~\eqref{eq:chartmass} is also $\Delta(c)+o(1)$
by~\eqref{eq:chart}. The two determinants differ at positive scales, but
by~\eqref{eq:minor} their ratio tends to one uniformly. Since $\chi_t\le1$,
\begin{equation}\label{eq:projbound}
 \big((\Phi_{0,t})\push\kappa_{t,a}\big)(D_*)\le
 (1+o(1))\,r^q\,\Leb^{N-n}(\pi_P(C)).
\end{equation}
This bound controls all mass that may merge under $\Phi_{0,t}$, because the
injective chart is applied before the pushforward is taken.

\step{The sharp constant.} Suppose that~\eqref{eq:cover} fails along a sequence
with $r\to0$. Passing to a subsequence, $c\to c_*\in E$ and $C\to C_*$ in the
Hausdorff distance, with $C_*$ compact and $e\in C_*$. By~\eqref{eq:chart} and
the continuity of $T_c$ on $E$, $C_*\subset\ker L_{c_*}$; moreover
$\diam C_*\le1$, and in the spherical case, after passing to a limit of the
centers of $D'$, $C_*$ lies in a closed ball of diameter one. The compact
projections $\pi_P(C)$ converge to $\pi_P(C_*)$ in the Hausdorff distance, so
upper semicontinuity of Lebesgue measure,~\eqref{eq:projcost}
and~\eqref{eq:c} give
\[
 \limsup\Leb^{N-n}(\pi_P(C))\le\Leb^{N-n}(\pi_P(C_*))
 =j_P(T_{c_*})\,\lambda_{\ker L_{c_*}}(C_*)\le c_P(c_*)\le C_E ,
\]
which contradicts~\eqref{eq:projbound}. No continuity of Hausdorff measures of
fibers under set convergence has been used. Figure~\ref{fig:cover} illustrates the preimage estimate.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[fill=ink!4,draw=ink!55,rounded corners=5pt] (.1,.15) rectangle (3.9,2.35);
\draw[teal,thick] plot[smooth] coordinates {(.55,.65) (.93,1.06) (1.67,1.10) (2.57,.85) (3.15,1.42) (3.45,1.8)};
\foreach \x/\y/\a/\b in {.9/1.26/.93/1.06,1.65/1.27/1.67/1.10,2.55/1.02/2.57/.85,3.15/1.55/3.15/1.42} {
 \fill[ink] (\x,\y) circle (1.35pt);\draw[-{Stealth[length=1.5mm]},ink!65] (\x,\y)--(\a,\b);\fill[teal] (\a,\b) circle (1.35pt);}
\node[figlabel] at (2,2.65) {Original cover member $D_*$};
\node[figlabel] at (2,-.18) {$\Phi_{0,t}(C')\subset D_*$, displacement $o(r)$};
\draw[flowarrow] (4.12,1.25)--(5.38,1.25) node[midway,above,figlabel] {rescale};
\draw[fill=ink!3,draw=ink!55,rounded corners=2pt] (5.6,.15) rectangle (9.6,2.35);
\draw[ink!70,dashed,thick] (6,1.27)--(9.2,1.27);
\draw[teal,thick] plot[smooth] coordinates {(6,.99) (6.1,1.05) (6.9,1.32) (7.7,1.25) (8.5,1.26) (9.1,1.38) (9.2,1.4)};
\foreach \x/\y in {6.1/1.05,6.9/1.32,7.7/1.25,8.5/1.26,9.1/1.38} {\draw[ink!60,-{Stealth[length=1.5mm]}] (\x,\y)--(\x,.48);}
\draw[ink!75,thick] (6.1,.48)--(9.1,.48);
\node[figlabel] at (7.6,2.65) {Normalized smooth chart};
\node[figlabel] at (7.6,1.97) {$G_{p,r,t}=0$};
\node[figlabel] at (7.6,-.18) {$\pi_P(C)\subset P^\perp$};
\end{tikzpicture}
\caption{Schematic of the sharp cover estimate. All preimages $C'$ of a cover member are included before transport; they lie within an $o(r)$ neighborhood of $D_*$. At $t\asymp r$, the normalized smooth preimage is contained in a graph in the injective chart $(G_{p,r,t},\pi_P)$. Only the projected Euclidean volume is estimated in the limit. The drawing represents coordinates, not metric geometry or any regularity of the limiting fiber.}
\label{fig:cover}
\end{figure}

\section{Simultaneous comparison and conclusion}\label{sec:finish}
\begin{lemma}\label{lem:conditional}
For each $0<\delta\le t_0$ there is a measurable family of finite measures
$\nu_{\delta,a}$ on $G$ that represents $N_\delta$ as in~\eqref{eq:kappa}.
Outside a Haar-null set of labels $a$, the measure $\nu_{\delta,a}$ is
concentrated on $E\cap F^{-1}(a)$ and
\begin{equation}\label{eq:alltimes}
 \nu_{\delta,a}\le(\Phi_{0,t})\push\kappa_{t,a}
 \qquad\text{for all }t=2^{-k}\le\delta,\ k\in\mathbb Z .
\end{equation}
\end{lemma}

\begin{proof}
For each such $t$, use~\eqref{eq:dom} to choose a Borel Radon--Nikodym density
$0\le\vartheta_t\le1$ of $N_\delta$ with respect to
$(\overline\Phi_{0,t})\push M_t$. Since $\overline\Phi_{0,t}$ does not change
labels,~\eqref{eq:kappa} shows that
$\nu_a^t=\vartheta_t(\cdot,a)\,(\Phi_{0,t})\push\kappa_{t,a}$ represents
$N_\delta$. Testing with the complement of the compact graph of $F|_E$ shows that
$\nu_a^t$ is concentrated on $E\cap F^{-1}(a)$ for almost every $a$. For each
member $B$ of a countable algebra generating the Borel sets of $G$ and every
Borel $A\subset H$, we have $\int_A\nu_a^t(B)\dd a=N_\delta(B\times A)$,
independently of $t$; hence the functions $a\mapsto\nu_a^t(B)$ agree almost
everywhere for different $t$. Outside the union of the exceptional sets over the
algebra and the countably many $t$, the finite measures $\nu_a^t$ agree on the
algebra, hence coincide. We define $\nu_{\delta,a}$ as this common measure off
the exceptional set and as zero on it.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:localreverse}]
\emph{The local inequality.}\enspace Fix $\delta$ and a label $a$ outside the null set of
Lemma~\ref{lem:conditional}, let $\eps>0$, and let $B\subset G$ be Borel.
Consider a cover of $B\cap E\cap F^{-1}(a)$ by sets of diameter less than
$\min(\delta,r_*)$ (balls in the spherical case), and replace each member by its
closure (by the closed ball of the same radius in the spherical case). For a
member $D_*$ of diameter $r>0$ choose a dyadic $t\in(r/2,r]$;
then~\eqref{eq:alltimes} and~\eqref{eq:cover} give
$\nu_{\delta,a}(D_*)\le(C_E+\eps)r^q$. A singleton has $\nu_{\delta,a}$-mass zero
if $q>0$, and at most $C_E+\eps$ if $q=0$, by the same bound applied to small
balls containing it. The same measure $\nu_{\delta,a}$ is used for every member,
whatever its scale. Summing, taking the infimum over covers and letting
$\eps\downarrow0$, we obtain
\[
 \nu_{\delta,a}(B)\le C_E\,\M^q_d(B\cap E\cap F^{-1}(a)).
\]
Integrating in $a$ and using~\eqref{eq:loss}, for Borel $B\subset E$,
\begin{equation}\label{eq:local}
 \int_B \Delta(p)\dd p=M_0(B\times H)
 \le C_E\,\mu_F(B)+\int_0^\delta\|R_t\|_{L^1}\dd t .
\end{equation}
Letting $\delta\downarrow0$ gives~\eqref{eq:objective}. Since~\eqref{eq:local}
holds for each $\delta$ separately, no intersection of exceptional sets over
uncountably many $\delta$ is needed.
\end{proof}

\subsection{Assembly of the main theorem}\label{sec:assembly}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The upper inequality and part~(ii) were proved in Proposition~\ref{prop:upper}.
Let $Q\ge R$. By Proposition~\ref{prop:square}, every compact set $E$ of
Section~\ref{sec:local} satisfies the tube hypothesis~\eqref{eq:tubesquare}, so
Proposition~\ref{prop:localreverse} applies to it.

\step{Removing the oscillation of $c_P$.} Fix $\eta>0$. Refine the compact sets
of Section~\ref{sec:local} by the preimages under the continuous function $c_P$
of the intervals $[(1+\eta)^l,(1+\eta)^{l+1}]$, $l\in\mathbb Z$, and apply
Proposition~\ref{prop:localreverse} to each resulting nonempty compact set $E$. For Borel
$B\subset E$,~\eqref{eq:projection} and~\eqref{eq:objective} give
\[
 \int_B\Co(L_p)\dd p=\int_B\frac{\Delta(p)}{c_P(p)}\dd p
 \le\frac{\max_E c_P}{\min_E c_P}\,\mu_F(B)
 \le(1+\eta)\,\mu_F(B).
\]
Make the countable cover disjoint by subtracting earlier pieces, and apply this
bound to the intersection of a given Borel set with each disjoint piece. The
points not covered contribute zero to both sides by
Proposition~\ref{prop:upper}. Summing and letting $\eta\downarrow0$ gives
$\int_B\Co(L_p)\dd p\le\mu_F(B)$ for every Borel $B\subset\Omega$. Together
with~\eqref{eq:upper} this proves~\eqref{eq:main} for indicator functions, and
monotone approximation by simple functions proves it, together with the
measurability statement, for every Borel $b\ge0$.
\end{proof}

\begin{corollary}[Comparison of fiber measures]\label{cor:conventions}
Assume the hypotheses of Theorem~\ref{thm:main} with $Q\ge R$. At points
where $L_p$ is onto put
\[
 \varpi(p)=\frac{I_{\SSS}(\ker L_p)}{I_{\HH}(\ker L_p)}\in(0,1],
\]
and put $\varpi(p)=1$ elsewhere. Then, for Haar-almost every $a\in H$,
\[
 \HH_d^q\res F^{-1}(a)=\varpi\,\SSS_d^q\res F^{-1}(a)
\]
as Borel measures on $\Omega$.
\end{corollary}

\begin{proof}
We have $0<\varpi\le1$ because every set $K\cap B$ admissible for
$I_{\SSS}(K)$ is admissible for $I_{\HH}(K)$, and $\varpi$ is measurable by
Lemma~\ref{lem:flat}; we replace it by a Borel function that agrees with it
almost everywhere, which changes neither side on almost every fiber by
Proposition~\ref{prop:upper}. The same proposition shows that the set where
$L_p$ is not onto is null on almost every fiber for both measures, and on the
remaining set $\mathcal C_{\HH}(L_p)=\varpi(p)\,\mathcal C_{\SSS}(L_p)$. Let
$B\subset\Omega$ be a bounded Borel set and $A\subset H$ a Borel set. Applying
Theorem~\ref{thm:main} with the Hausdorff convention and the weight
$\ind_{B\cap F^{-1}(A)}$, and with the spherical convention and the weight
$\varpi\ind_{B\cap F^{-1}(A)}$, gives the same right-hand side. Hence
\[
 \int_A\HH^q_d(B\cap F^{-1}(a))\dd a
 =\int_A\int_{B\cap F^{-1}(a)}\varpi\dd\SSS^q_d\dd a
\]
for every Borel $A$, so the two fiber integrands agree for almost every $a$.
By the upper inequality and the boundedness of the coarea factors, both are
finite for almost every $a$. Taking a countable algebra generating the Borel
sets of each piece of an exhaustion of $\Omega$ by bounded Borel sets, and
discarding a countable union of null sets of labels, the uniqueness of finite
measures gives the assertion. No rectifiability of the fibers is used.
\end{proof}

\appendix
\section{An independent check in the split case}\label{app:split}
This appendix gives a second proof of the reverse inequality at points where
the differential splits. It uses only Section~\ref{sec:upper}, elementary
topology in equal dimension and slicing along subgroups, and so checks the
projection and volume factors independently of the transport argument.

\paragraph{Equal homogeneous dimension.}
The area formula of Magnani~\cite{MagArea} covers this case; here is a short
argument in our normalization. Suppose $Q=R$. Then $\M^0_d$ is counting measure,
and by the upper bound $\mu_F$ is absolutely continuous. At a point $p$ where
$L_p$ is onto, its kernel is trivial, so $N=n$ and $T_p$ is invertible, and
$F^{p,r}\to L_p$ uniformly on the closed unit ball $B_1$. Put
$g_r(X)=\log F^{p,r}(\exp X)$ on $\log B_1$. Let $C$ be a compact subset of the
interior of $\log B_1$, and let $\varrho>0$ be such that the closed Euclidean
$\varrho$-balls about the points of $C$ lie in that interior. For $X_0\in C$ and
small $r$ the map
\[
 X\longmapsto X+T_p^{-1}(T_p X_0-g_r(X))
\]
sends the $\varrho$-ball about $X_0$ into itself, by uniform convergence, so
Brouwer's theorem gives a point with $g_r(X)=T_pX_0$. Hence
$T_pC\subset g_r(\log B_1)$. The unit sphere is Haar-null by exact scaling of
balls, so exhausting the interior gives
\[
 \liminf_{r\downarrow0}\frac{\mu_F(\clB(p,r))}{|\clB(p,r)|}\ge|\det T_p|=\Co(L_p),
\]
because the counting integral over $\clB(p,r)$ is at least the volume of
$F(\clB(p,r))=F(p)\delta_rF^{p,r}(B_1)$. Differentiating the absolutely
continuous measure $\mu_F$, and using~\eqref{eq:upper} at the other points,
proves the counting formula without graph transport.

\paragraph{A fixed transverse subgroup.}
Suppose that at the points under consideration there is a graded subgroup $S$ on
which $L_p$ is an isomorphism onto $H$. Choosing a countable dense family of
graded subalgebras with the required layer dimensions, and using that
transversality is an open condition, we may work on uniform compact pieces $E$
as in Section~\ref{sec:local} with $P=\log S$ fixed. The group $S$ is a Carnot
group, since its Lie algebra is graded isomorphic to $\h$. Put $U=P^\perp$. The
map
\[
 (v,s)\longmapsto \exp(v)s,\qquad v\in U,\quad s\in S,
\]
is a global bijection, by recursive solution in the grades, and has Jacobian of
absolute value one for $dv\,ds$ in the induced coordinates. Let $q_S$ denote
the $v$-coordinate of its inverse; $q_S$ is constant on the left cosets of $S$.
Left multiplication by $x$ induces on $v$ a triangular map whose grade-$j$
component is $v_j+\pr_{U_j}(\log x)_j$ plus terms of lower grade, so it
preserves volume; dilations multiply this volume by $r^q$. On $\ker L_c$ the map
$q_S$ has a triangular logarithmic expression with diagonal blocks
$\pr_{U_j}|_{\ker T_c\cap V_j}$; it is injective there, with absolute Jacobian
$j_P(T_c)$.

By uniform transversality,
$\min\{d_H(e,L_c(s)):c\in E,\ s\in S,\ d(e,s)=1\}>0$. After shrinking the
diameters of the compact pieces, uniform differentiability excludes two distinct
points of the same fiber in the same coset of $S$ within one piece; to see this,
normalize their difference by their distance and use the minimum. For compact
$B\subset E$, the counting formula just proved on each coset, followed by
Fubini's theorem, gives
\begin{equation}\label{eq:split}
 \int_B \Delta(p)\dd p
 =\int_H \Leb^{N-n}(q_S(B\cap F^{-1}(a)))\dd a .
\end{equation}
Here we used that for almost every coset the ambient differential restricts to
the differential along the coset at almost every point (Fubini), that the
multiplicity is zero or one, and that the relevant indicator is measurable since
$(q_S,F)(B)$ is compact.

Consider a compact portion of a fiber inside a cover member of diameter $r$,
translate one of its points to $e$ and dilate by $1/r$. Any subsequential
Hausdorff limit as $r\to0$, after convergence of the chosen points to some
$c\in E$, lies in $\ker L_c$ by uniform differentiability; in the spherical case
we keep track of the containing balls. By the volume rules above and upper
semicontinuity of the volume of compact projections, the volume of the
$q_S$-image in the original scale is at most $(C_E+o(1))r^q$, uniformly; the
proof is the contradiction argument in the last step of Lemma~\ref{lem:cover},
with $q_S$ in place of $\pi_P$. Summing over fine covers in~\eqref{eq:split}
gives~\eqref{eq:objective} for compact $B$; for $q>0$ singletons project to
null sets, and $q=0$ was treated above. Inner regularity of $\Delta\dd p$ extends
the inequality to Borel $B\subset E$, and refining by $c_P$ gives the same factor
as in~\eqref{eq:main}.

\section{Maps defined on a measurable set}\label{app:subset}
We now extend the argument to Lipschitz maps defined on a Haar measurable set.
The point is to handle data that need not admit a Carnot-valued Lipschitz
extension. The key observation is that the error of an interpolation outside
the data set is integrated only on shrinking neighborhoods of that set.

\begin{theorem}\label{thm:subset}
Let $\Sigma\subset G$ be Haar measurable and $F\colon\Sigma\to H$ Lipschitz.
For almost every $p\in\Sigma$ there is a unique graded homomorphism $L_p$, the
relative Pansu differential, such that
\[
 d_H\big(F(p)^{-1}F(y),L_p(p^{-1}y)\big)=o(d(p,y))
 \qquad(\Sigma\ni y\to p).
\]
The conclusions of Theorem~\ref{thm:main} hold with $\Omega$ replaced by
$\Sigma$, $b$ by a nonnegative relatively Borel weight, and $\dpansu F_p$ by
$L_p$; when $\Sigma$ is not Borel, the inner integral is understood on almost
every fiber with respect to the completed measure.
\end{theorem}

The existence of the relative differential is due to
Magnani~\cite[Theorem~3.9]{MagArea}. The construction below also produces the
full ambient blow-ups needed for the smoothing argument.

\subsection*{A continuous interpolation with controlled higher-layer speeds}
Assume first that $\Sigma$ is nonempty and compact, and write
$\rho_\Sigma(x)=\dist_d(x,\Sigma)$. We construct a continuous map
$\widehat F\colon G\to H$, smooth on $G\setminus\Sigma$ and equal to $F$ on
$\Sigma$, such that
\begin{align}
 d_H(\widehat F(x),F(a))&\le C d(x,a)
                &&(x\in G,\ a\in\Sigma),\label{eq:cross}\\
 \big|(\theta_{\widehat F(x)}d\widehat F_x X)_j\big|
 &\le C\rho_\Sigma(x)^{j-1}
                &&(x\notin\Sigma,\ X\in V_1,\ |X|\le1),
 \label{eq:vertical}
\end{align}
where $X$ acts as a left-invariant derivative at $x$ and the subscript $j$
denotes the $W_j$-component.

For each $k\in\mathbb Z$ take a maximal $2^k/16$-separated subset of the shell
$\{2^k\le\rho_\Sigma<2^{k+1}\}$. Around each of its points $x_i$, of scale
$r_i=2^k$, place a translated and dilated smooth bump with values in $[0,1]$,
equal to one on the ball of radius $r_i/16$ and supported in the ball of radius
$r_i/8$. At a point of $G\setminus\Sigma$ the scales of the bumps that do not
vanish there are comparable to $\rho_\Sigma$, and their number is bounded, by
separation and volume scaling; by maximality the sum of the bumps is at least
one. Dividing by the sum gives a smooth partition of unity $\{\psi_i\}$ on
$G\setminus\Sigma$ with $|X\psi_i(x)|\le C/\rho_\Sigma(x)$ for horizontal unit
$X$. Choose nearest points $a_i\in\Sigma$ to $x_i$ and put
\[
 \widehat F(x)=\barc\Big(\sum_i\psi_i(x)\,\delta^{\rm Dirac}_{F(a_i)}\Big)
 \quad(x\notin\Sigma),\qquad \widehat F=F\ \text{on }\Sigma.
\]
Fix $x\notin\Sigma$, put $r=\rho_\Sigma(x)$ and choose a nearest point
$a_x\in\Sigma$. All $a_i$ involved at $x$ lie within $Cr$ of $a_x$. Apply the
normalization $z\mapsto\delta_{1/r}(F(a_x)^{-1}z)$ to the target values: the
normalized atoms are bounded, and the normalized logarithmic center is a
polynomial in moments whose horizontal derivatives at $x$ are $O(1/r)$, with
$a_x$ and $r$ held fixed. By equivariance of the center, rescaling
gives~\eqref{eq:vertical} and $d_H(\widehat F(x),F(a_x))\le Cr$. The triangle
inequality and the Lipschitz bound on $\Sigma$ give~\eqref{eq:cross}, which also
gives continuity at $\Sigma$.

Consequently $h_H\circ\widehat F$ is CC-Lipschitz. Along a horizontal path of
bounded speed this follows from~\eqref{eq:vertical} with $j=1$ off the closed set
of times spent in $\Sigma$, and from the Lipschitz bound on that closed set; the
two estimates are combined using the first and last contact times in any
interval that meets the closed set. Taking the infimum over horizontal paths
gives the claim.

\subsection*{Tangents and the upper bound on the data set}
At a density point $p$ of $\Sigma$, for each fixed $M$,
\begin{equation}\label{eq:holes}
 \sup_{d(p,x)\le Mr}\rho_\Sigma(x)/r\longrightarrow0\qquad(r\downarrow0).
\end{equation}
Otherwise for some $\eps>0$ and a sequence $r\downarrow0$ there would be
points $x$ with $d(p,x)\le Mr$ and $\rho_\Sigma(x)\ge\eps r$. The balls
$B_d(x,\min(\eps/2,1)r)$ are disjoint from $\Sigma$ and contained in
$B_d(p,(M+1)r)$, contradicting density. The blow-ups
$\widehat F^{p,r}$ are bounded on fixed boxes by~\eqref{eq:cross}. For $x,y$ in a
fixed rescaled box, choosing nearest data points in the original scale and
using~\eqref{eq:cross} twice gives
\[
 d_H(\widehat F^{p,r}(x),\widehat F^{p,r}(y))
 \le \operatorname{Lip}(F)\,d(x,y)+o(1)
\]
uniformly on the box, by~\eqref{eq:holes}. Hence every sequence $r\to0$ has a
subsequence along which the blow-ups converge locally uniformly to a Lipschitz
map, by finite nets and a diagonal argument. At a density point of $\Sigma$ that
is also a common Lebesgue point of the horizontal derivatives of
$h_H\circ\widehat F$, the argument of Section~\ref{sec:diff} identifies every
such limit with the same graded homomorphism. Thus $\widehat F$ has full ambient
blow-ups at almost every point of $\Sigma$; their restrictions give the relative
differential, which is unique by~\eqref{eq:holes}.

For the upper bound, repeat the proof of Proposition~\ref{prop:upper} with the
compact pieces $\Sigma\cap\clB(p,r)$ centered at these good points. The
proposition is not applied to the interpolation $\widehat F$, which need not be
Lipschitz. The rescaled content of a fiber of $F$ in $\Sigma\cap\clB(p,r)$ is
bounded by that of the corresponding fiber of the continuous map
$\widehat F^{p,r}$ in the unit ball, and the uniform convergence of the blow-ups
gives the same reverse Fatou bound. Using Lebesgue points of
$\ind_\Sigma\Co(L_\cdot)$, extended by zero, and disjoint balls in an open set $U$
covering almost every point of $U\cap\Sigma$, and noting that the null-set
estimate uses only values on $\Sigma$, we obtain
$\mu_F(B)\le\int_B\Co(L_p)\dd p$ for Borel $B\subset\Sigma$. No estimate on
fibers of $\widehat F$ outside $\Sigma$ is needed.

\subsection*{The additional error in lifting}
Take a uniform compact piece $E\subset\Sigma$ as in Section~\ref{sec:local},
defined using the full blow-ups of $\widehat F$. The hypothesis of
Proposition~\ref{prop:localreverse} that remains to be verified is the tube
integral~\eqref{eq:tubesquare}. For $(p,t)$ with $\dist_d(p,E)\le8t$ let
$f=\widehat F^{p,t}$, let $A$ be the radius of
Proposition~\ref{prop:lift}, and put
\[
 h_{p,t}(u)=\rho_\Sigma(p\delta_t u)/t,\qquad
 \eta(p,t)=\frac{1}{|\Bcc_A|}\int_{\Bcc_A}h_{p,t}(u)\dd u .
\]
Both $h_{p,t}$ and $\log f$ are uniformly bounded on $\Bcc_A$: a nearest data
point to $p$ lies within $8t$ of $p$ and within $Ct$ of all sampled points
$p\delta_tu$, so~\eqref{eq:cross} applies twice.

Let $\gamma$ be a horizontal path in $\Bcc_A$ with one of the fixed speed bounds
of Proposition~\ref{prop:lift}. Then $\log(f\circ\gamma)$ is Lipschitz with a
uniform bound. Off the data set,~\eqref{eq:vertical} bounds the
left-trivialized velocity in layer $j$ by $Ch_{p,t}(\gamma)^{j-1}$, because the
horizontal speed is scaled by $t$ and the target coordinates of grade $j$ by
$t^{-j}$. On the closed set of times spent in the data set, the metric Lipschitz
bound for pairs of such times gives the bound in logarithmic coordinates on the
fixed range, and the two are combined as before. At almost every time in that
closed set the higher-layer components of the left-trivialized velocity vanish:
at a point of coordinate differentiability that is an accumulation point of the
set, take difference quotients of logarithmic group increments along the set,
whose grade-$j$ components are $O(|\Delta s|^j)$; isolated times form a
countable set. Hence, along the whole path, the velocity has bounded
first-layer component, and since $h_{p,t}$ is bounded, the sum of the norms of
its higher-layer components is at most $Ch_{p,t}(\gamma)$ almost everywhere.

Now apply Lemma~\ref{lem:perturbedpath} instead of Lemma~\ref{lem:path} to the
two curves in the proof of Proposition~\ref{prop:lift}. Left translation of the
actual curve does not change its left-trivialized velocity, and the first-layer
difference is still $e_f(x\gamma(s))-e_f(x)$, since the model curve is driven by
$D\xi$. The additional error in~\eqref{eq:increment} is at most
$C\int_0^1h_{p,t}(x\gamma(s))\dd s$, and the averaging over right translates
used for the relation loops and for the value fit bounds its integral in $x$ by
$C\eta(p,t)$. Where the proof of Proposition~\ref{prop:lift} used the Lipschitz
bound of $f$ for the boundedness of $f$ and of the fitted coefficients, we use
instead~\eqref{eq:cross} and the fixed positive definite Gram matrix of $1$
and $h_G$ on $\Bcc_A$. Hence~\eqref{eq:fit}--\eqref{eq:almost} hold with
$\epsilon$ replaced by $\epsilon+\eta(p,t)$, with constants uniform on the tube.
The moment argument applied to the smoothing of $\widehat F$ gives
\begin{equation}\label{eq:exsq}
 |\Ut|+|\off\Bt|
 \le C\big(\beta_A(h_H\circ\widehat F;p,t)+\eta(p,t)\big).
\end{equation}

The new term is square integrable on the required tube. By Jensen's inequality
and the substitution $y=p\delta_tu$, with $C_0$ depending on $A$ and the
distances,
\begin{align}
 \int_{\{\dist_d(p,E)\le8t\}}\eta(p,t)^2\dd p
 &\le C t^{-Q}\int_{\{\dist_d(p,E)\le8t\}}
      \int_{\{d(p,y)\le C_0t\}}\left(\frac{\rho_\Sigma(y)}{t}\right)^2\dd y\dd p
      \notag\\
 &\le C'\int_{\{0<\rho_\Sigma(y)\le (C_0+8)t\}}
            \left(\frac{\rho_\Sigma(y)}t\right)^2\dd y ,\label{eq:holeint}
\end{align}
because for fixed $y$ the admissible $p$ form a set of volume at most $Ct^Q$,
and $E\subset\Sigma$. For fixed $y$ with $\rho_\Sigma(y)>0$,
\[
 \int_{\rho_\Sigma(y)/(C_0+8)}^\infty\Big(\frac{\rho_\Sigma(y)}{t}\Big)^2\frac{dt}{t}
 =\frac{(C_0+8)^2}{2}.
\]
Consequently the integral of~\eqref{eq:holeint} over $t\in(0,\delta)$ with
respect to $dt/t$ is at most $C''|\{0<\rho_\Sigma\le(C_0+8)\delta\}|$, which
tends to zero as $\delta\downarrow0$ since $\Sigma$ is compact. The first term
in~\eqref{eq:exsq} is handled by Lemma~\ref{lem:scalar}.

\begin{proof}[Proof of Theorem~\ref{thm:subset}]
\emph{Compact data.}\enspace Choose the compact uniform tangent pieces $E$ and
fixed graded minors as in Section~\ref{sec:local}, using the full ambient
blow-ups of $\widehat F$. The restriction of $\widehat F$ to $E$ equals $F|_E$
and is Lipschitz, and~\eqref{eq:exsq}, Lemma~\ref{lem:scalar}
and~\eqref{eq:holeint} give the tube hypothesis~\eqref{eq:tubesquare}. Thus Proposition~\ref{prop:localreverse} applies on each
piece to $\widehat F$, with the initial graph labeled by $F|_E$. The right side
of~\eqref{eq:objective} only involves $B\subset E$, where $\widehat F=F$.
Refine each compact piece by the closed multiplicative intervals
$[(1+\eta)^l,(1+\eta)^{l+1}]$ for $c_P$, and make the resulting countable cover
disjoint by subtracting earlier pieces. On each disjoint Borel piece the
integral of $\Co(L_p)=\Delta(p)/c_P(p)$ is bounded by $(1+\eta)$ times the
integrated fiber measure there, as in the assembly of Theorem~\ref{thm:main}.
The exceptional and nonsurjective points have zero contribution by the upper
bound on the data. Summing and letting $\eta\downarrow0$ proves the reverse
inequality; monotone approximation gives the formula for weights. No ambient
Lipschitz bound on $\widehat F$ is assumed.

\step{Measurable data.} Exhaust $\Sigma$, up to a Haar-null set, by an increasing
sequence of compact sets. At a density point of one of them where its relative
differential exists, every point of $\Sigma$ within distance $r$ of the base
point lies within $o(r)$ of that compact set, by~\eqref{eq:holes}, and the
Lipschitz bounds of $F$ and of the homomorphism transfer the expansion to
$\Sigma$. Hence the relative differentials agree almost everywhere on these sets.
The remainder is null on almost every fiber by the ball-cover estimate of
Proposition~\ref{prop:upper}, so relatively Borel weights can be integrated there
with completed measures, and monotone convergence along the exhaustion proves the
assertion. The case $Q<R$ uses only the dimension estimate of
Proposition~\ref{prop:upper}.
\end{proof}

\section{Examples and scope}\label{app:audit}
\paragraph{Distinct Heisenberg groups.}
Let $\omega_m$ denote the standard symplectic form on the first layer $\R^{2m}$
of $\mathbb H^m$. A graded homomorphism $\mathbb H^m\to\mathbb H^n$ has a
horizontal part $A\colon\R^{2m}\to\R^{2n}$ and a central multiplier $c\in\R$,
and bracket preservation means $\omega_n(Au,Av)=c\,\omega_m(u,v)$. If the
homomorphism is onto, then $c\ne0$ and $A$ is onto; nondegeneracy of
$c\,\omega_m$ then forces $\ker A=0$, so $m=n$. Thus for $m>n$ every Pansu
differential fails to be surjective, the coarea factor vanishes identically,
and~\eqref{eq:main} says that almost every fiber is $\M^{2(m-n)}_d$-null. For
$m<n$ the image is Haar-null by Theorem~\ref{thm:main}(ii). This agrees with
the nonexistence of nontrivial coarea formulae between Heisenberg groups
in~\cite{Mag}. In contrast, the next example has a surjective differential and
no graded complementary subgroup.

\paragraph{A nonsplit quotient of the Engel group.}
Let $X,Y,Z,W$ be an orthonormal graded basis of the Engel algebra with
$[X,Y]=Z$, $[X,Z]=W$ and all other brackets of basis vectors zero, and project
onto the Heisenberg algebra spanned by $X,Y,Z$ by killing the central ideal
$\R W$. Then $Q=7$, $R=4$ and $q=3$. A graded complement of the kernel would
contain horizontal lifts of two independent target generators, and these
generate the whole Engel algebra; hence no graded complement exists. Take
$P=\operatorname{span}(X,Y,Z)$ with $E_1=X$, $E_2=Y$, $E_3=Z$.
In~\eqref{eq:bracket}, the bracket $[X,Y]=Z$ repeats a retained column,
$[Y,Z]=0$, and the term from $[X,Z]=W$ involves $\Bt(W)$, which is entirely
off-grade because $W$ has weight three and the target has no third layer.
Thus~\eqref{eq:bracket} reduces to
$\Gamma_t=\beta_t(W,Y)=t^{-1}\det(\Ut,\Bt(W),\Bt(Y))$. For the quotient map
itself $\Delta=j_P=J_3=1$, and the factor is $1/\imk(\exp\R W)$.

\paragraph{Free nilpotent quotients.}
For $m\ge2$ and $l\ge2$, project the free nilpotent group of step $l+1$ on $m$
generators onto the free nilpotent group of step $l$ on the same generators, and
let $P$ be the sum of the first $l$ layers. Any graded section would contain the
full first layer, which generates the whole source, so the map does not split.
Brackets of weights adding up to at most $l$ lie in the span of the retained
columns; brackets of weight $l+1$ are mapped by the normalized derivative only to
off-grade components; higher brackets vanish. Here $q=(l+1)\dim V_{l+1}$, and
$J_n=j_P=\Delta=1$ for the canonical quotient in matching bases. For both
quotient maps above the smoothing is exact and $\Ut=0$; for nonlinear maps with
such differentials the same bracket estimates apply on a piece with this
transversal. When a bracket has a nonzero component outside $P$ in an existing
target grade, the excess-column argument of Lemma~\ref{lem:defect} is needed even
if its own matching-grade component does not vanish, as in the next example.

\paragraph{A bracket in a nonzero target grade.}
Let $G$ be the product of the free step-two group on $X_1,\ldots,X_4$ with a
horizontal line generated by $U$. Write $Z_{ij}=[X_i,X_j]$ for $i<j$ and use
orthonormal graded bases. Let $L$ map $X_1,\dots,X_4$ to an orthonormal
symplectic basis of the first layer of the second Heisenberg group, with
symplectic pairs $(1,2)$ and $(3,4)$, kill $U$, send $Z_{12}$ and $Z_{34}$ to
the unit central generator, and send all other $Z_{ij}$ to zero. This map does
not split: horizontal lifts of the four basis vectors differ from the $X_i$ only
by multiples of the central vector $U$, so their brackets still span a
six-dimensional space. For $P=\operatorname{span}(X_1,\ldots,X_4,Z_{12})$ we have
$Q=17$, $R=6$, $\Delta=1$, $J_5=\sqrt2$ and $j_P=1/\sqrt2$. The determinant for
the pair $(3,4)$ contains the two spatial columns $\Bt(Z_{34})$ and
$\Bt(Z_{12})$; their matching-grade parts can both be nonzero, but they lie in
one target line. This example tests the cancellation and the projection factor
at the same time. Moreover, for an arbitrary fitted slope $D$ into this target,
the source relations $[U,X_i]=0$ in~\eqref{eq:relations} give
$|\omega_0(DU,DX_i)|\le C\epsilon$, where $\omega_0$ is the horizontal
symplectic form; these constraints on a fit need not hold exactly.

\paragraph{Euclidean targets.}
If $H=\R^k$ with $1\le k\le Q$, then at a surjective point every column of $P$
has weight one and every bracket in the defect has weight two, so its normalized
derivative is entirely off-grade. The kernel of the differential is
$\ker D_HF_p\oplus\bigoplus_{j\ge2}V_j$, where $D_HF_p$ is the restriction of
$T_p$ to $V_1$, and~\eqref{eq:main} becomes
\[
 \int_{\R^k}\int_{F^{-1}(a)} b\dd\M_d^{Q-k}\dd a
 =\int_\Omega b(p)\,\frac{\sqrt{\det(D_H F_p(D_H F_p)^*)}}
 {\imk\big(\exp(\ker D_H F_p\oplus\bigoplus_{j\ge2}V_j)\big)}\dd p ,
\]
the integrand being zero where $D_HF_p$ has rank less than $k$. For
$\mathbb H^n\to\R^{2n}$ the kernel is the center $\exp(\R Z)$, with $Z$ a unit
central vector. Since $\exp(zZ)=\delta_{|z|^{1/2}}\exp(\pm Z)$, we have
$d(e,\exp(zZ))=c_Z|z|^{1/2}$ with $c_Z=d(e,\exp Z)$; hence
$I_{\HH}(\exp\R Z)=c_Z^{-2}$ and the coarea factor for $\HH^2_d$ is
$c_Z^2|\det D_HF|$. Antonelli and Young~\cite[Theorem~1.1]{AY} normalize the
two-dimensional Hausdorff measure so that vertical segments have their
Euclidean length; in exponential coordinates in which $Z$ has unit length this
measure is $c_Z^{-2}\HH^2_d$, and the factor becomes $|\det D_HF|$, in agreement
with their theorem. For the spherical measure one must instead keep $I_{\SSS}$ as
defined in~\eqref{eq:I}.

\paragraph{Scope.}
The open-domain argument does not depend on Appendix~\ref{app:subset}. For
measurable domains the interpolation need only be continuous and
satisfy~\eqref{eq:cross}--\eqref{eq:vertical}; in particular, no Carnot-valued
Lipschitz extension theorem is used or obtained. The coarea identity is an
averaged statement. It does not assert uniqueness of limiting trajectories, local
manifold structure of all fibers, a deterministic area formula on every regular
fiber, or autonomous rough Frobenius integrability.

\section*{Statement on the use of artificial intelligence}
The text of this manuscript, including the mathematical arguments, was fully
generated by OpenAI Astra~6.3. This manuscript remains subject to independent
human mathematical review.


\begin{thebibliography}{99}\small\raggedright
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\bibitem{AY} G. Antonelli and R. Young,
\emph{Area of H\"older curves and coarea formula on the Heisenberg group},
preprint (2026), \href{https://arxiv.org/abs/2605.15987}{arXiv:2605.15987}.
\bibitem{Basalaev} S. G. Basalaev,
\emph{The coarea formula for projections of Lipschitz maps of Carnot groups},
Sb. Math. \textbf{216} (2025), no.~9, 1211--1230.
\href{https://doi.org/10.4213/sm10158e}{doi:10.4213/sm10158e}.
\bibitem{Corni} F. Corni,
\emph{A reverse coarea-type inequality in Carnot groups},
Ann. Inst. Fourier (Grenoble) \textbf{72} (2022), no.~1, 155--185.
\href{https://doi.org/10.5802/aif.3474}{doi:10.5802/aif.3474}.
\bibitem{Dor} J. R. Dorronsoro,
\emph{A characterization of potential spaces},
Proc. Amer. Math. Soc. \textbf{95} (1985), 21--31.
\href{https://doi.org/10.1090/S0002-9939-1985-0796440-3}{doi:10.1090/S0002-9939-1985-0796440-3}.
\bibitem{FO} K. F\"assler and T. Orponen,
\emph{Dorronsoro's theorem in Heisenberg groups},
Bull. Lond. Math. Soc. \textbf{52} (2020), 472--488.
\href{https://doi.org/10.1112/blms.12341}{doi:10.1112/blms.12341}.
\bibitem{JNV} A. Julia, S. Nicolussi Golo and D. Vittone,
\emph{Area of intrinsic graphs and coarea formula in Carnot groups},
Math. Z. \textbf{301} (2022), 1369--1406.
\href{https://doi.org/10.1007/s00209-021-02916-2}{doi:10.1007/s00209-021-02916-2}.
\bibitem{JNVLip} A. Julia, S. Nicolussi Golo and D. Vittone,
\emph{Lipschitz functions on submanifolds of Heisenberg groups},
Int. Math. Res. Not. IMRN \textbf{2023}, no.~9, 7399--7422.
\href{https://doi.org/10.1093/imrn/rnac066}{doi:10.1093/imrn/rnac066}.
\bibitem{Kar} M. B. Karmanova,
\emph{Noncontact mappings of general Carnot groups and a coarea formula},
Siberian Math. J. \textbf{66} (2025), no.~4, 952--973.
\href{https://doi.org/10.1134/S0037446625040081}{doi:10.1134/S0037446625040081}.
\bibitem{KV} M. Karmanova and S. Vodopyanov,
\emph{A coarea formula for smooth contact mappings of Carnot--Carath\'eodory spaces},
Acta Appl. Math. \textbf{128} (2013), 67--111.
\href{https://doi.org/10.1007/s10440-013-9822-7}{doi:10.1007/s10440-013-9822-7}.
\bibitem{KMX} B. Kleiner, S. M\"uller and X. Xie,
\emph{Pansu pullback and exterior differentiation for Sobolev maps on Carnot groups},
\href{https://arxiv.org/abs/2007.06694}{arXiv:2007.06694}, version~2 (2021), \S3.
\bibitem{Koz} A. Kozhevnikov,
\emph{Propri\'et\'es m\'etriques des ensembles de niveau des applications diff\'erentiables sur les groupes de Carnot},
Ph.D. thesis, Universit\'e Paris-Sud, 2015.
\href{https://theses.fr/2015PA112073}{Thesis record}.
\bibitem{MagArea} V. Magnani,
\emph{Differentiability and area formula on stratified Lie groups},
Houston J. Math. \textbf{27} (2001), 297--323.
\href{https://cvgmt.sns.it/paper/763/}{Article record}.
\bibitem{Mag} V. Magnani,
\emph{On a general coarea inequality and applications},
Ann. Acad. Sci. Fenn. Math. \textbf{27} (2002), 121--140.
\href{https://www.acadsci.fi/mathematica/Vol27/magnani.pdf}{Article}.
\bibitem{MagNote} V. Magnani,
\emph{Note on coarea formulae in the Heisenberg group},
Publ. Mat. \textbf{48} (2004), 409--422.
\href{https://cvgmt.sns.it/paper/1729/}{Article record}.
\bibitem{MagScalar} V. Magnani,
\emph{The coarea formula for real-valued Lipschitz maps on stratified groups},
Math. Nachr. \textbf{278} (2005), 1689--1705.
\href{https://cvgmt.sns.it/paper/717/}{Article record}.
\bibitem{MagNonhor} V. Magnani,
\emph{Non-horizontal submanifolds and coarea formula},
J. Anal. Math. \textbf{106} (2008), 95--127.
\href{https://cvgmt.sns.it/paper/524/}{Article record}.
\bibitem{MagImplies} V. Magnani,
\emph{Area implies coarea}, Indiana Univ. Math. J. \textbf{60} (2011), 77--100.
\href{https://doi.org/10.1512/IUMJ.2011.60.4172}{doi:10.1512/IUMJ.2011.60.4172}.
\bibitem{MST} V. Magnani, E. Stepanov and D. Trevisan,
\emph{A rough calculus approach to level sets in the Heisenberg group},
J. Lond. Math. Soc. (2) \textbf{97} (2018), 495--522.
\href{https://doi.org/10.1112/jlms.12115}{doi:10.1112/jlms.12115}.
\bibitem{Pan} P. Pansu,
\emph{M\'etriques de Carnot--Carath\'eodory et quasiisom\'etries des espaces
sym\'etriques de rang un}, Ann. of Math. (2) \textbf{129} (1989), 1--60.
\href{https://doi.org/10.2307/1971484}{doi:10.2307/1971484}.
\bibitem{Rigot} S. Rigot,
\emph{Isodiametric inequality in Carnot groups},
Ann. Acad. Sci. Fenn. Math. \textbf{36} (2011), 245--260.
\href{https://doi.org/10.5186/aasfm.2011.3615}{doi:10.5186/aasfm.2011.3615}.
\bibitem{Ryoo} S.-Y. Ryoo,
\emph{Quantitative nonembeddability of groups of polynomial growth into
uniformly convex spaces}, J. Funct. Anal. \textbf{291} (2026), 111491.
\href{https://doi.org/10.1016/j.jfa.2026.111491}{doi:10.1016/j.jfa.2026.111491}.
Theorem and equation numbers in the text refer to
\href{https://arxiv.org/abs/2207.11305v2}{arXiv:2207.11305v2}, where the
Dorronsoro theorem for Carnot groups is Theorem~22, with main inequality~(8).
\end{thebibliography}
\end{document}